\DocumentMetadata{lang=en-US,tagging=on,pdfversion=1.7}
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath,microtype}
\usepackage[margin=1in,headheight=15pt,headsep=14pt,footskip=30pt]{geometry}
\usepackage{xcolor,fancyhdr}
\usepackage{booktabs,tabularx}
\usepackage{tikz}
\ExplSyntaxOn
\bool_if_exist:NT \g__tag_float_sect_bool
  { \bool_gset_false:N \g__tag_float_sect_bool }
\cs_if_exist:cT { __socket_tagsupport/tikz/picture/end_plug_alt:w }
  {
    \tl_set_eq:Nc \l_tmpa_tl { __socket_tagsupport/tikz/picture/end_plug_alt:w }
    \regex_replace_once:nnNT {2\+\c{pgf@picmaxx}} {2+\c{pgf@picmaxy}} \l_tmpa_tl
      { \cs_set_eq:cN { __socket_tagsupport/tikz/picture/end_plug_alt:w } \l_tmpa_tl }
  }
\ExplSyntaxOff
\tagpdfsetup{role/new-attribute={enumerate}{/O /List /ListNumbering /Decimal}}
\makeatletter
\let\c@figure\c@table
\makeatother
\definecolor{linkblue}{RGB}{0,85,170}
\usepackage[unicode,colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\usepackage{bookmark}
\usepackage{hypcap}
\makeatletter
\newcommand{\proofstep}[1]{\paragraph{#1.}\leavevmode\bookmark[level=2,dest=\@currentHref]{#1}}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\theoremstyle{plain}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.06em #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi\kern.1em #1}}
\newcommand{\shortname}{Zeta zeros as 1-d Dirac eigenvalues}
\newcommand{\D}{\mathcal D}
\newcommand{\V}{\mathcal V}
\newcommand{\PT}{\mathcal{PT}}
\newcommand{\tr}{\operatorname{Tr}}
\hypersetup{pdftitle={Zeta zeros as 1-d Dirac eigenvalues},
 pdfauthor={Richard S. Laugesen},
 pdfsubject={Dirac and scalar first order operators for Riemann and Dedekind zeta zeros},
 pdfkeywords={Dirac operator, scalar first order operator, integral condition, Jordan chains, Riemann zeta function, Dedekind zeta functions, CC BY 4.0}}
\title{\shortname}
\author{Richard S. Laugesen}
\makeatletter
\renewcommand{\@maketitle}{%
  \begingroup\centering
  {\LARGE\bfseries\@title\par}
  \medskip
  {\large\@author\par}
  \endgroup}
\makeatother
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext[0]{\par
\noindent First version 13~December~2026. Revised 20~December~2026.}
\endgroup

\begin{abstract}
We construct a nonselfadjoint Dirac operator on the line whose eigenvalues are exactly the zeros of Riemann's $\xi(\tfrac12+iz)$, with algebraic multiplicities equal to the orders of the zeros. The operator has analytic coefficients and compact resolvent. Its generalized eigenfunctions are complete in $L^2(\R;\C^2)$. We further obtain the same spectrum with the same multiplicities from a scalar first order differential operator whose domain is restricted to functions of integral zero. Both constructions extend to the Dedekind zeta function of every number field and do not require the Riemann hypothesis.
\end{abstract}
\vspace{-0.45\baselineskip}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 5pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 5pt}

\section{Introduction and main result}

Do we really need two differential equations to obtain the Riemann zeta zeros as eigenvalues? We first use Riemann's Fourier formula to construct a Dirac operator on the line whose eigenvalues correspond precisely to the nontrivial zeros, with multiplicities preserved. We then show that a single first order equation suffices, provided we require functions in the domain of the scalar operator to have integral zero.

Write $\xi(s)=\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s)$, so that the zeros of \(\xi\) are precisely the nontrivial zeros of \(\zeta\), with multiplicities preserved. Translating and rotating, we consider the entire function $\Xi(z)=\xi(\tfrac12+iz)$. Riemann's Fourier formula (see Csordas \cite[(1.1)--(1.2)]{Cs}) represents it as
\begin{equation}\label{Fourier}
 \Xi(z)=\int_\R F(x)e^{2izx}\,dx
\end{equation}
where the kernel is
\begin{equation}\label{kernel}
 F(x)=4\sum_{m=1}^{\infty}
 \big(2\pi^2m^4e^{9x}-3\pi m^2 e^{5x}\big)e^{-\pi m^2e^{4x}}.
\end{equation}
Section~\ref{ends} proves formula \eqref{Fourier} and recalls the positivity and evenness of $F$.

We take
\[
q= - \frac{F'}{2F}
\]
(see Figure~\ref{profiles} for graphs of $F$ and $q$). Why the factor $1/2$ in this logarithmic derivative? Because below we want the first component $u$ of a Dirac eigenfunction to be $u(x)=\sqrt{F(x)}e^{izx}$, so that $u^2$ is the integrand in \eqref{Fourier}. Then $u'=(iz-q)u$. Choose the second component $v$ to satisfy $(uv)'=iu^2$. Integrating over the line now gives $\Xi(z)=0$ if the product $uv$ vanishes at both ends.

Write \(Y=(u,v)\), understood as a column vector. Define the Dirac operator on \(L^2(\mathbb R;\mathbb C^2)\) by
\begin{equation}\label{Dirac}
 \boxed{\displaystyle
 \D=-i\begin{pmatrix}1&0\\0&-1\end{pmatrix}\frac{d}{dx}
       -i q(x)I+\begin{pmatrix}0&0\\1&0\end{pmatrix}},
 \qquad
 \operatorname{dom}\D=\{Y\in H^1(\R;\C^2):qY\in L^2(\mathbb R;\mathbb C^2)\}.
\end{equation}
The coefficient $q$ extends holomorphically to a strip about $\R$, as we show in Section~\ref{ends}. The coupling constant from the first component to the second is $1$, and the domain is independent of \(z\).

The coupling goes only one way, which already rules out symmetry for the Dirac operator $\D$, as the following calculation shows. Taking $Y=(\varphi,0)$ and $Z=(0,\varphi)$ with $0\ne\varphi\in C_c^\infty(\R;\C)$, we find
\[
 \langle\D Y,Z\rangle=\|\varphi\|_2^2\ne 0=\langle Y,\D Z\rangle.
\]
Here and below, angle brackets denote the $L^2$ inner product that is linear in the first variable. For scalar functions $\langle u,v\rangle=\int_\R u\overline v\,dx$, and for vector functions we sum over the components.

For the main theorem, let us denote parity and time reversal operations by
\[
 (\mathcal P Y)(x)=Y(-x),\qquad
 (\mathcal T Y)(x)=\overline{Y(x)}.
\]
A generalized eigenfunction at \(z\in\C\) is a nonzero \(Y\in\operatorname{dom}(\mathcal D^k)\) satisfying \((\mathcal D-z)^kY=0\) for some \(k\geq1\).

\begin{theorem}[Spectral interpretation of nontrivial Riemann zeta zeros]\label{main}
The Dirac operator $\D$ is closed, has compact resolvent and commutes with the antilinear involution $(\PT Y)(x)=\overline{Y(-x)}$. Its coefficients extend holomorphically to a strip about $\R$. Its spectrum is discrete and, for each $z\in\C$,
\[
 z\in\sigma(\D)\quad\Longleftrightarrow\quad \Xi(z)=0.
\]
If \(\lambda\) is a zero of order \(m\) of \(\Xi\), then \(\mathcal D\) has exactly one Jordan block at \(\lambda\), of size \(m\). Further, $\D$ is not boundedly similar to a normal operator. The generalized eigenfunctions of $\D$ span a dense subspace of $L^2(\R;\C^2)$.
\end{theorem}

The proof of Theorem~\ref{main} in Sections~\ref{ends} and~\ref{complete} is independent of the Riemann hypothesis (RH). For the reality of the spectrum one may appeal separately to the OpenAI preprint \cite[Theorem 1.1]{O}.

The Hilbert--P\'olya conjecture \cite[p.~325]{L} seeks a selfadjoint operator whose eigenvalues encode the nontrivial zeros of the Riemann zeta function, so that selfadjointness would imply RH. Our Dirac operator is nonselfadjoint and cannot even be made selfadjoint by a bounded similarity. By Theorem~\ref{main}, though, RH is indeed equivalent to the reality of the spectrum of $\D$. This equivalence realizes one feature of P\'olya's original suggestion, as recalled in his 1982 letter to Odlyzko \cite{Po}.

Since $\D$ commutes with the antilinear involution $\PT$, any nonreal eigenvalues occur in complex conjugate pairs. Symmetry alone does not force the spectrum to be real. For $t<0$ the operator $\D+itxI$ is $\PT$-symmetric and has nonreal eigenvalues by Theorem~\ref{transition} in Section~\ref{flow}.

Section~\ref{conjugation} uses a simpler Dirac operator to identify the positive zeros of $\Xi$ as reflectionless frequencies. Section~\ref{scalar} recovers the same spectrum and algebraic multiplicities with a scalar first order operator acting on functions of integral zero (Theorem~\ref{scalarthm}) and explains why the first equation must change (Proposition~\ref{rigidity}). Section~\ref{numberfields} extends both constructions to all number fields (Theorem~\ref{ded} and Corollary~\ref{dedscalar}).

\paragraph{The zero count and the zeros.}
At the scale specified in Section~\ref{count}, the massive Rindler model of Sierra \cite{Si} and Kr\"uger's perturbations \cite{K1,K2} at any fixed prime cutoff reproduce only the two principal terms of the Riemann--von Mangoldt count, of orders $T\log T$ and $T$. \emph{These models do not recover the zeta zeros with their multiplicities}, as we prove in Corollary~\ref{cutoff} of Section~\ref{count}. After the two terms are subtracted, the eigenvalue counts have bounded remainders while the zero count has unbounded fluctuations.

\paragraph{Relation to earlier work.}
Hedenmalm \cite[Theorems~3.3.1 and~3.3.3 and Remark~3.3.4]{H} gave a spectral interpretation of the zeros of $\Xi$ by a scalar second order boundary problem. In Section~\ref{count} we show how to convert Hedenmalm's generalized eigenvalue problem into an ordinary eigenvalue problem for our scalar first order operator $T$ with compact resolvent. We also relate his eigenfunction to our scalar and Dirac eigenfunctions. The transformation depends on $z$ and hence does not establish an equivalence of operators. Table~\ref{comparison} compares his problem with both of ours.

\begin{table}[htbp]
\centering
\small
\caption{Three spectral interpretations of the zeta zeros. Here $m$ denotes the order of the corresponding zero of $\Xi$. A dash means that the paper states no such result.}\label{comparison}
\medskip
\renewcommand{\arraystretch}{1.28}
\tagpdfsetup{table/header-rows={1},table/header-columns={1}}
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}l*{2}{>{\centering\arraybackslash}X}>{\centering\arraybackslash}p{.215\linewidth}@{}}
\toprule
\textbf{Feature} & \textbf{Hedenmalm} \cite{H} & \textbf{Dirac system} (Th.~\ref{main}) & \textbf{Scalar operator} (Th.~\ref{scalarthm}) \\
\midrule
Eigenproblem & Second order equation & First order system & First order equation \\
Interval & $(0,\infty)$ & $\R$ & $\R$ \\
Selection of eigenvalues & Decay faster than any power & Square integrability & Square integrability and zero integral \\
Geometric multiplicity & $1$ & $1$ & $1$ \\
Algebraic multiplicity & \textemdash & $m$ & $m$ \\
Compact resolvent & \textemdash & Yes & Yes \\
Generalized eigenfunctions are complete & \textemdash & Yes & Yes \\
All number fields & \textemdash & Yes & Yes \\
\bottomrule
\end{tabularx}
\end{table}

In the operator pencil of Hedenmalm's boundary value problem \cite[Theorem~3.3.3]{H}, the spectral parameter $z$ multiplies a first order differential operator. In the eigenvalue equation $\D Y=zY$ for the Dirac operator \eqref{Dirac}, it multiplies the identity.

Yakaboylu \cite[Theorem 3.3 and Remark 3.6]{Y} obtained the zeros of \(\Xi\) as the point spectrum of an operator whose residual spectrum contains a half-plane. In his Hankel transform representation a single integral condition selects the eigenvalues of a first order equation. Section~\ref{scalar} compares the two scalar problems and shows how confinement at both ends gives compact resolvent and excludes all additional spectrum in our problem.

Contreras-Hip and Ingram \cite[Theorem~7.12]{CI} use the distribution of the range of a Brownian bridge to construct a selfadjoint operator with compact resolvent whose eigenvalues are the zeros of $\Xi$, counted with multiplicity. To construct their Hilbert space they use the reality of the zeros of $\Xi$, invoking their Theorem~1.1.

\section{How the two ends select a zero (proof of Theorem~\ref{main})}\label{ends}

For the benefit of readers coming from spectral theory, we include proofs of Riemann's classical Fourier formula \eqref{Fourier} and of the positivity and evenness of its kernel $F$. We then study $q$ and derive the eigenvalue condition. Solving the inhomogeneous problem will rule out extra spectrum and give the multiplicities.

\proofstep{Riemann's Fourier formula and its kernel}
We first prove \eqref{Fourier} for $\im z<-\tfrac12$. In this half-plane $s=\tfrac12+iz$ satisfies $\re s=\tfrac12-\im z>1$, so that $\zeta(s)=\sum_{m=1}^\infty m^{-s}$. When we insert \eqref{kernel} into \eqref{Fourier}, absolute convergence justifies termwise integration, as the substitution below shows. Writing $e^{2izx}=e^{(2s-1)x}$ and substituting $w=\pi m^2e^{4x}$, we find that the contribution of the $m$-th term in \eqref{kernel} to $\int_\R F(x)e^{2izx}\,dx$ is
\[
 \pi^{-s/2}m^{-s}\int_0^\infty (2w-3)w^{s/2}e^{-w}\,dw
 =\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)m^{-s},
\]
where the last step uses $\Gamma(a+1)=a\Gamma(a)$. Summing over $m$ yields $\xi(s)=\xi(\tfrac12+iz)=\Xi(z)$, establishing \eqref{Fourier} in the half-plane $\im z<-\tfrac12$.

To extend \eqref{Fourier} to all $z\in\C$, we need decay of $F$ at both ends. By \eqref{kernel}, $F$ decays faster than every exponential at $+\infty$. At $-\infty$ we use the evenness of $F$, which we now verify. Put
\[
 \theta(t)=\sum_{m\in\mathbb Z}e^{-\pi m^2t}\quad(t>0),\qquad G(x)=e^x\theta(e^{4x}).
\]
Jacobi's identity $\theta(1/t)=\sqrt t\,\theta(t)$ makes $G$ even. Termwise differentiation yields $4F=G''-G$, and so $F$ too is even, and decays faster than every exponential as $|x| \to \infty$. Thus the Fourier integral is entire in $z$. Since $\Xi$ is entire, \eqref{Fourier} follows by analytic continuation from the half-plane. For further background on $\zeta$ and $\xi$, see Edwards \cite[Chapters~1 and~9]{E}.

The evenness and positivity of $F$ are classical (see Csordas \cite[Theorem~2.1]{Cs}, who credits P\'olya). For positivity, let $x\geq0$ and note each summand in \eqref{kernel} is positive since $2\pi m^2e^{4x}>3$. Hence $F>0$ on $\R$. Changing $x$ to $-x$ in \eqref{Fourier} shows that $\Xi(-z)=\Xi(z)$. In particular $\Xi$ is real on $\R$ and $\Xi(0)=\int_\R F(x)\,dx>0$. Put
\[
 Q=-\tfrac12\log F,
\]
so that $Q$ is even and $q=Q'$ is odd.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  alt={Both plots span x from minus one half to one half. On the left, the kernel F
       forms a symmetric bell, peaking near 1.79 at zero and falling almost to
       zero at both ends. On the right, q rises from about minus 42 through the
       origin to 42, steepening toward both ends.},
  x=184pt,font=\small,
  guide/.style={draw=black!22,line width=.3pt},
  axis/.style={draw=black!68,line width=.55pt},
  graph/.style={draw=linkblue,line width=1.25pt,line join=round,line cap=round}]
\newcommand{\xticksat}[1]{%
  \foreach \t in {-0.5,-0.25,0,0.25,0.5}
    \draw[axis] (\t,#1) -- ++(0,-3pt) node[below,text=black,inner sep=2pt] {$\t$};
  \node[anchor=base,yshift=-11.5pt] at (0.59,#1) {$x$};}
\begin{scope}[y=48pt]
  \foreach \t in {0,0.5,1,1.5,2}
    \draw[guide] (-.5,\t) node[left,text=black,inner sep=4pt] {$\t$} -- (.5,\t);
  \draw[guide] (0,0) -- (0,2);
  \draw[axis] (-.5,2) -- (-.5,0) -- (.5,0);
  \xticksat{0}
  \node[font=\normalsize] at (-.36,1.71) {$F(x)$};
  \foreach \s in {-1,1}{
    \draw[graph,xscale=\s] (0,1.7867876)
      .. controls (0.01041667,1.7867876) and (0.02083333,1.76466722) .. (0.03125,1.72245842)
      .. controls (0.04166667,1.68024963) and (0.05208333,1.61801738) .. (0.0625,1.54136511)
      .. controls (0.07291667,1.46471285) and (0.08333333,1.37375804) .. (0.09375,1.27628741)
      .. controls (0.10416667,1.17881679) and (0.11458333,1.07497014) .. (0.125,0.97274964)
      .. controls (0.13541667,0.87052914) and (0.14583333,0.77005123) .. (0.15625,0.67756455)
      .. controls (0.16666667,0.58507786) and (0.17708333,0.50063268) .. (0.1875,0.42744162)
      .. controls (0.19791667,0.35425056) and (0.20833333,0.29228269) .. (0.21875,0.24157431)
      .. controls (0.22916667,0.19086593) and (0.23958333,0.15132933) .. (0.25,0.1207549)
      .. controls (0.26041667,0.09018048) and (0.27083333,0.06847315) .. (0.28125,0.05259859)
      .. controls (0.29166667,0.03672403) and (0.30208333,0.02662226) .. (0.3125,0.01962524)
      .. controls (0.32291667,0.01262822) and (0.33333333,0.00872275) .. (0.34375,0.00615037)
      .. controls (0.35416667,0.00357799) and (0.36458333,0.0023555) .. (0.375,0.00158307)
      .. controls (0.38541667,0.00081064) and (0.39583333,0.0005111) .. (0.40625,0.00032623)
      .. controls (0.41666667,0.00014136) and (0.42708333,0.00008657) .. (0.4375,0.00005228)
      .. controls (0.44791667,0.000018) and (0.45833333,0.00001108) .. (0.46875,0.00000631)
      .. controls (0.47916667,0.00000154) and (0.48958333,0.00000103) .. (0.5,0.00000055);
  }
\end{scope}
\begin{scope}[xshift=236pt,yshift=48pt,y=1.06667pt]
  \foreach \t in {-40,-20,0,20,40}
    \draw[guide] (-.5,\t) node[left,text=black,inner sep=4pt] {$\t$} -- (.5,\t);
  \draw[guide] (0,-45) -- (0,45);
  \draw[axis] (-.5,45) -- (-.5,-45) -- (.5,-45);
  \draw[axis] (-.5,0) -- (.5,0);
  \xticksat{-45}
  \node[font=\normalsize] at (-.36,32) {$q(x)$};
  \foreach \s in {-1,1}{
    \draw[graph,scale=\s] (0,0)
      .. controls (0.02083333,0.78028771) and (0.04166667,1.56080928) .. (0.0625,2.38704563)
      .. controls (0.08333333,3.21328198) and (0.10416667,4.08527599) .. (0.125,5.04403594)
      .. controls (0.14583333,6.00279589) and (0.16666667,7.04793853) .. (0.1875,8.21906584)
      .. controls (0.20833333,9.39019315) and (0.22916667,10.68694736) .. (0.25,12.153316)
      .. controls (0.27083333,13.61968464) and (0.29166667,15.25538483) .. (0.3125,17.11352227)
      .. controls (0.33333333,18.97165972) and (0.35416667,21.05195236) .. (0.375,23.42080235)
      .. controls (0.39583333,25.78965235) and (0.41666667,28.44673204) .. (0.4375,31.476279)
      .. controls (0.45833333,34.50582596) and (0.47916667,37.90743548) .. (0.5,41.78864521);
  }
\end{scope}
\end{tikzpicture}
\caption{The kernel $F$ and the Dirac coefficient $q$, with $F(1/2)\approx 5.5\cdot 10^{-7}$ and $q(1/2)\approx 41.8$.}\label{profiles}
\end{figure}

To prove that \(q\) extends holomorphically to a strip about \(\mathbb R\), we now allow \(x\) to be complex in \eqref{kernel}. The series converges locally uniformly in \(|\operatorname{Im}x|<\pi/8\), since \(\operatorname{Re}(e^{4x})>0\) there. Hence \(F\) is holomorphic in this strip. On smaller closed strips the first term dominates as $\re x\to+\infty$, giving
\[
 F(x)=8\pi^2 e^{9x-\pi e^{4x}}\big(1+O(e^{-4\re x})\big)
 \quad(\re x\longrightarrow+\infty).
\]
The asymptotic formula for \(F(x)\) as \(\operatorname{Re}x\to-\infty\) is obtained by replacing \(x\) with \(-x\) on the right-hand side, by evenness of $F$. Notice that the asymptotic formula excludes zeros of $F$ near both ends of each smaller strip. Positivity on the intervening compact real interval lets us narrow the strip to exclude all zeros. Hence $q$ is holomorphic on a sufficiently narrow strip. Its reality and oddness on $\R$ give the $\PT$ symmetry of $\D$. On a still smaller strip, Cauchy's estimates justify differentiating the asymptotic formula to obtain
\begin{equation}\label{tails}
 q(x)=2\pi e^{4x}-\tfrac92+O(e^{-4x}),\qquad q'(x)=8\pi e^{4x}+O(e^{-4x})
 \quad (x\longrightarrow+\infty).
\end{equation}

\proofstep{The operator domain and compact embedding}%
The domain of \(\mathcal D\) is \(\mathcal V\oplus\mathcal V\), where
\[
\mathcal V=\{u\in H^1(\mathbb R;\mathbb C):qu\in L^2(\mathbb R;\mathbb C)\},\qquad
\|u\|_{\mathcal V}^2=\|u\|_{H^1}^2+\|qu\|_2^2.
\]
This $\V$ is complete: for a Cauchy sequence $(u_n)$ in $\V$, we may write $u_n\to u$ in $H^1(\R;\C)$ and $qu_n\to v$ in $L^2(\R;\C)$, so that local boundedness of $q$ implies $v=qu$. Thus $u_n\to u$ in $\V$, proving completeness.

Write $\|\cdot\|_2$ for the $L^2$ norm of scalar or vector valued functions. We use $\|\cdot\|$ for the operator norm from $L^2$ to $L^2$, even when the range lies in $\V$ or $\V\oplus\V$. For linear functionals on $L^2$, $\|\cdot\|$ denotes the corresponding dual norm.

The diagonal entries of $\D$ are
\[
 A=-i(\partial_x+q) \quad \text{and} \quad B=i(\partial_x-q).
\]
The graph norms of \(A\) and \(B\) are \(\big(\|u\|_2^2+\|(\partial_x\pm q)u\|_2^2\big)^{\!1/2}\) respectively. For $u\in C_c^\infty(\R;\C)$ integration by parts gives
\[
 \|(\partial_x\pm q)u\|_2^2=\|u'\|_2^2+\|qu\|_2^2\mp\int_\R q'|u|^2\,dx.
\]
Since $|q'|\leq q^2/2+C$ by \eqref{tails} and oddness of $q$, we obtain
\[
 \|u'\|_2^2+\tfrac12\|qu\|_2^2\leq\|(\partial_x\pm q)u\|_2^2+C\|u\|_2^2.
\]
The estimate extends to $\V$ by cutoff and mollification. Taking the plus sign for $u\in\V$ and the minus sign for $v\in\V$, we obtain the graph norm estimates
\begin{equation}\label{graph}
\begin{aligned}
 \|u\|_{\V}&\leq C(\|u\|_2+\|Au\|_2),\\
 \|v\|_{\V}&\leq C(\|v\|_2+\|Bv\|_2).
\end{aligned}
\end{equation}
The reverse bounds follow from the triangle inequality, and so both graph norms are equivalent to $\|\cdot\|_{\V}$. Hence $\V$ is complete in each graph norm and so $A$ and $B$ are closed. Since the coupling is bounded, $\D$ is also closed.

The embedding \(\mathcal V\hookrightarrow L^2(\mathbb R;\mathbb C)\) is compact by Rellich compactness on finite intervals and the tail estimate
\[
\int_{|x|>R}|u|^2\,dx
\leq\frac{\|qu\|_2^2}{q(R)^2}
\]
for sufficiently large \(R\), by \eqref{tails} and oddness of \(q\).

We next show that \(\mathcal V\) is the maximal domain for each differential expression. Suppose \(u,(\partial_x\pm q)u\in L^2(\mathbb R;\mathbb C)\). Then \(u\in H^1_{\rm loc}(\mathbb R;\mathbb C)\). Choose \(\chi\in C_c^\infty(\mathbb R;\mathbb C)\) equal to \(1\) near zero. Applying \(\partial_x\pm q\) to \(\chi(x/R)u\) introduces just one extra term, \(R^{-1}\chi'(x/R)u\), bounded in \(L^2\) uniformly for \(R\geq1\). Thus \eqref{graph} bounds \(\chi(x/R)u\) uniformly in \(\V\). Since the cutoff equals one on intervals expanding to \(\R\), we conclude that \(u\in\V\).

We shall later use maximality in the following form. If \(u,f\in L^2(\mathbb R;\mathbb C)\) satisfy \((A-z)u=f\) or \((B-z)u=f\) in the sense of distributions, then \(u\) belongs to the maximal domain of \(A\) or \(B\), respectively, and so \(u\in\mathcal V\), meaning that \(u'\) and \(qu\) are separately square integrable. In particular, every square integrable distributional solution \(Y=(u,v)\) of the eigenvalue equation belongs to \(\operatorname{dom}\mathcal D\), since \(Au=zu\) and \(Bv=zv-u\) both belong to \(L^2(\mathbb R;\mathbb C)\). Hence \(qY\in L^2(\mathbb R;\mathbb C^2)\).

\proofstep{Eigenvalues \texorpdfstring{$\Longrightarrow$}{⟹} Riemann zeta zeros}%
The two diagonal equations have reciprocal integrating factors, as follows. For \(z\in\mathbb C\) put
\[
h_z(x)=e^{-Q(x)+izx}=\sqrt{F(x)}e^{izx}.
\]
Since
\[
\frac{h_z'}{h_z}=iz-q ,
\]
the equations \((A-z)u=0\) and \((B-z)v=0\) reduce to \((u/h_z)'=0\) and \((h_zv)'=0\), respectively. By the asymptotic decay of \(F\) and the growth of \(q\) in \(\eqref{tails}\), we see that \(h_z\in\mathcal V\) and that \(1/h_z\) grows at both ends.

Now suppose \(Y=(u,v)\) is an eigenfunction of \(\mathcal D\) with eigenvalue \(z\), so that
\[
(A-z)u=0,\qquad (B-z)v=-u.
\]
The first equation gives \(u=ch_z\) for some \(c\neq0\), since if $c=0$ then \(v\) would be a nonzero multiple of \(1/h_z\), contradicting square integrability. Dividing the eigenfunction by \(c\), we may therefore assume \(u=h_z\).

Since \(v\in H^1(\mathbb R;\mathbb C)\) is bounded and \(h_z\) tends to zero at both ends, the product \(h_zv\) vanishes at both ends. The second equation $(B-z)v=-u$ and the condition at $-\infty$ now yield
\begin{equation}\label{primitive}
 (h_z v)'=i h_z^2,\qquad
 v(x)=\frac{i}{h_z(x)}\int_{-\infty}^x h_z(s)^2\,ds .
\end{equation}
Integration of $(h_z v)'=i h_z^2$ implies that
\[
0=-i\int_{\mathbb R}(h_zv)'(s)\,ds
= \int_{\mathbb R} h_z(s)^2 \,ds
=\int_{\mathbb R}F(s)e^{2izs}\,ds
=\Xi(z)
\]
by Riemann's formula \eqref{Fourier}. Thus $\rho=\tfrac12+iz$ is a nontrivial zero of $\zeta$.

We have thus identified the only possible eigenfunction, up to normalization. To prove the converse, we must still show that whenever $\Xi(z)=0$, the function $v$ in \eqref{primitive} belongs to $\V$. We shall do so by solving the two inhomogeneous equations in turn, which will also enable us to construct the resolvent.

\proofstep{A uniformly bounded right inverse for \texorpdfstring{$A-z$}{A − z}}%
Put $y=\im z$. By oddness of $q$ and its growth at $\pm \infty$, we can choose a point $x_0=x_0(y)$ such that $q(x_0)=-y$. The usual integrating factor $1/h_z$ reduces $(A-z)u=f$ to $(u/h_z)'=if/h_z$. Thus for $f\in L^2(\R;\C)$ we define
\[
 (U_z f)(x)=i h_z(x)\int_{x_0}^x \frac{f(s)}{h_z(s)}\,ds .
\]
We shall show that $U_z:L^2(\R;\C)\to\V$ is a right inverse for $A-z:\V\to L^2(\R;\C)$ and that $\|U_z f\|_2\leq C\|f\|_2$ with $C$ independent of $z$.

Let
\[
M=\int_\R [1-q'(x)]_+\,dx<\infty .
\]
For $r\geq0$ we have
\[
\begin{aligned}
\pm\big(q(x_0\pm r)+y\big)
&=\int_0^r q'(x_0\pm t)\,dt\\
&\geq\int_0^r\big(1-[1-q'(x_0\pm t)]_+\big)\,dt\\
&\geq r-M.
\end{aligned}
\]
Since \((\log|h_z|)'=-(q+y)\), the preceding inequality implies
\[
\frac{d}{dr}\log|h_z(x_0\pm r)|\leq M-r.
\]
For \(s\) between \(x_0\) and \(x\), put \(a=|s-x_0|\) and \(b=|x-x_0|\), so that \(b-a=|x-s|\). Integrating from \(a\) to \(b\), we obtain
\[
\begin{aligned}
\log\left|\frac{h_z(x)}{h_z(s)}\right|
&\leq M(b-a)-\tfrac12(b^2-a^2)\\
&\leq M|x-s|-\tfrac12|x-s|^2.
\end{aligned}
\]
Hence
\[
|h_z(x)/h_z(s)|\leq e^{-|x-s|^2/2+M|x-s|}.
\]
Putting \(K(t)=e^{-t^2/2+M|t|}\), we have \(K\in L^1(\mathbb R)\) and
\[
|U_zf|\leq K*|f|.
\]
Hence Young's convolution inequality yields \(\|U_z f\|_2\leq\|K\|_1\|f\|_2\) uniformly in \(z\), so that $U_z$ is uniformly $L^2$-bounded. Moreover, \(u=U_zf\) satisfies \((u/h_z)'=if/h_z\), and so \((A-z)u=f\) in the sense of distributions. Maximality of the domain now implies that \(u\in\mathcal V\). Thus \((A-z)U_z=I\) on \(L^2(\R;\C)\), so that $U_z$ is a right inverse.

\proofstep{A left inverse for \texorpdfstring{$B-z$}{B − z} and solvability of the second equation}%
To construct the resolvent we must solve $(\D-z)(u,v)=(f,g)$. The first equation leaves a free constant $a$ in $u=U_z f+a h_z$. How should we choose $a$ so that the second equation $(B-z)v=g-u$ is solvable?

More generally, given $k\in L^2(\R;\C)$, we seek $v\in\V$ satisfying
\[
 (B-z)v=k.
\]
As we saw above, the homogeneous equation has only the zero solution in $\V$. We shall show that the inhomogeneous equation is solvable precisely when $k$ satisfies one linear condition.

To identify this condition, we use the bilinear pairing without complex conjugation
\[
[u,v]=\langle u,\overline v\rangle=\int_\R uv\,dx.
\]
For $u,v\in\V$ integration by parts yields
\[
 [(A-z)u,v]=[u,(B-z)v].
\]
Let \(U_z^{\rm t}\) denote the transpose of \(U_z\) with respect to this pairing. Since \([u,v]=\langle u,Jv\rangle\) with \(Jv=\overline v\), we have \(U_z^{\rm t}=JU_z^*J\) and hence \(\|U_z^{\rm t}\|=\|U_z\|\). To see how the right inverse for \(A-z\) yields a left inverse for \(B-z\), take \(f\in L^2(\R;\C)\) and \(v\in\V\). Then
\[
[f,v]=[(A-z)U_zf,v]
=[U_zf,(B-z)v]
=[f,U_z^{\rm t}(B-z)v].
\]
Since \(f\) is arbitrary, \(U_z^{\rm t}\) is a left inverse for \(B-z\), meaning that
\[
 U_z^{\rm t}(B-z)v=v\qquad(v\in\V).
\]
Consequently the only possible solution of \((B-z)v=k\) is \(v=U_z^{\rm t}k\). When does this candidate solve the equation?

If $v$ solves the equation, then necessarily
\[
 [h_z,k]=[h_z,(B-z)v]=[(A-z)h_z,v]=0.
\]
Conversely, suppose $[h_z,k]=0$ and put $v=U_z^{\rm t}k$. For each test function $\varphi$, the right inverse property $(A-z)U_z=I$ implies that $U_z(A-z)\varphi-\varphi$ belongs to $\ker(A-z)=\C h_z$. Pairing with $k$ therefore yields
\[
 [(A-z)\varphi,v]=[U_z(A-z)\varphi,k]=[\varphi,k].
\]
Thus $(B-z)v=k$ in the sense of distributions. Boundedness of $U_z^{\rm t}$ gives $v\in L^2(\R;\C)$, and so $Bv=k+zv$ is square integrable. Maximality now implies $v\in\V$.

\begin{figure}[p]
\capstart
\centering
\definecolor{waveorange}{RGB}{183,66,0}
\definecolor{wavefill}{RGB}{207,221,234}

\caption[Dirac eigenfunctions at the first three positive eigenvalues]{\small
Dirac eigenfunctions at the first three positive eigenvalues.
As the eigenvalue $\gamma$ increases, more oscillations fit under exactly the same envelope in the left column, since $u_\gamma(x)=h_\gamma(x)=\sqrt{F(x)}e^{i\gamma x}$.
With this normalization, the real part of each component is even and the imaginary part is odd. The second component is smaller than it looks: the vertical scale on the right has been magnified by a factor of $25$. From top to bottom, the norm ratio $\|v_\gamma\|_2/\|u_\gamma\|_2$ of the second component to the first is approximately $3.78\%$, $2.44\%$ and $2.04\%$.
\par\smallskip\noindent\parbox{\linewidth}{%
\emph{What keeps the second component from blowing up at $+\infty$?} An exact balance in the first component! For real $\gamma$, the cross term integrates to zero by oddness, and so
\[
 \Xi(\gamma)=\int_\R u_\gamma(x)^2\,dx
 =\|\re u_\gamma\|_2^2-\|\im u_\gamma\|_2^2 .
\]
Thus if the two curves in the left column did not have \emph{exactly the same $L^2$ norm}, formula~\eqref{primitive} would force the modulus of the second component $v_\gamma$ to tend to infinity as $x \to \infty$.}
\par\smallskip
The plots were generated directly from the explicit formulas for the eigenfunctions, using the known values of the first three positive zeros of $\Xi$. To improve numerical stability we evaluated \eqref{primitive} by Gauss--Legendre quadrature, replacing~$\int_{-\infty}^x$~by~$-\int_x^\infty$ when $x\geq0$.}\label{eigenfunctions}
\end{figure}

\proofstep{Riemann zeta zeros \texorpdfstring{$\Longrightarrow$}{⟹} eigenvalues}%
Now suppose \(z=\lambda\) is a zero of \(\Xi\). Then
\[
[h_\lambda,h_\lambda]=\Xi(\lambda)=0
\]
by \(\eqref{Fourier}\). Thus the solvability condition holds with \(k=-h_\lambda\), and so \(v_\lambda=-U_\lambda^{\rm t}h_\lambda\) belongs to \(\mathcal V\) and satisfies
\[
(B-\lambda)v_\lambda=-h_\lambda.
\]
Since \((A-\lambda)h_\lambda=0\), we conclude that \(Y_\lambda=(h_\lambda,v_\lambda)\) is an eigenfunction of \(\mathcal D\) with eigenvalue \(\lambda\) (see Figure~\ref{eigenfunctions}). In particular, by \eqref{primitive},
\[
 v_\lambda(x)=-(U_\lambda^{\rm t}h_\lambda)(x)
 =\frac{i}{h_\lambda(x)}\int_{-\infty}^x h_\lambda(s)^2\,ds.
\]

\proofstep{The resolvent and exclusion of other spectrum}%
The construction of the resolvent rests on a simple observation. The first equation \((A-z)u=f\) leaves one free parameter, while the second equation \((B-z)v=g-u\) imposes a single solvability condition. As we now show, the coefficient of the free parameter in that condition is precisely $\Xi(z)$. Thus the same function whose zeros characterize the eigenvalues appears naturally in the denominator of the resolvent formula.

\begin{samepage}
Given $f,g\in L^2(\R;\C)$, we seek $u,v\in\V$ satisfying $(\D-z)(u,v)=(f,g)$. The general solution of $(A-z)u=f$ is $u=U_z f+a h_z$ with $a\in\C$. The solvability condition for $(B-z)v=g-u$ reads
\[
 0=[h_z,g-u]=[h_z,g-U_z f]-a\Xi(z),
\]
and hence
\[
 a\Xi(z)=[h_z,g-U_z f].
\]
\end{samepage}
If $\Xi(z)\ne0$, then this condition determines $a$ uniquely and we obtain
\begin{equation}\label{inverse}
 u=U_zf+h_z\frac{[h_z,g-U_zf]}{\Xi(z)},\qquad
 v=U_z^{\rm t}(g-u).
\end{equation}
The resolvent $R_{\D}(z)\coloneqq(\D-z)^{-1}$ mapping $(f,g)$ to $(u,v)$ is bounded on $L^2(\R;\C^2)$ by \eqref{inverse}, since $U_z$ and $U_z^{\rm t}$ are bounded. Thus every $z$ with $\Xi(z)\ne0$ belongs to the resolvent set of $\D$. Since every zero of \(\Xi\) is an eigenvalue, we conclude that the spectrum is exactly the zero set of \(\Xi\):
\[
\sigma(\mathcal D)=\sigma_p(\mathcal D)=\{z\in\mathbb C:\Xi(z)=0\},
\]
where \(\sigma_p(\mathcal D)\) denotes the point spectrum. The zero set has no finite accumulation point because \(\Xi\) is entire and not identically zero.

For fixed $z$ with $\Xi(z)\ne0$, substituting $Au=f+zu$ and $Bv=g-u+zv$ into the graph norm estimates \eqref{graph} shows that $R_{\D}(z)$ maps bounded sets in $L^2(\R;\C^2)$ into bounded sets in $\V\oplus\V$. The compact embedding $\V\hookrightarrow L^2(\R;\C)$ then yields compactness of $R_{\D}(z)$. Compactness of the resolvent ensures that each eigenvalue has finite algebraic multiplicity. Thus the spectrum is discrete.

\proofstep{Zero orders and Jordan blocks}%
To determine the algebraic multiplicities of the eigenvalues, we examine the growth of the resolvent near each zero of $\Xi$. We first establish the two-sided norm estimate
\begin{equation}\label{res}
 \frac{\Xi(iy)}{|\Xi(z)|}\leq\|R_{\D}(z)\|\leq
 C\left(1+\frac{\Xi(iy)}{|\Xi(z)|}\right)
\end{equation}
when $\Xi(z)\ne0$, where $y=\im z$ and $C$ is independent of $z$. Both bounds will be useful again in Section~\ref{complete}.

Recall that $|h_z|=h_{iy}$, and hence by Riemann's formula \eqref{Fourier},
\[
 \|h_z\|_2^2=\int_\R F(x)e^{-2yx}\,dx=\Xi(iy).
\]
For the lower bound in \eqref{res}, choose $f=0$ and $g=\overline{h_z}$ in \eqref{inverse}. Then
\[
 u=h_z\frac{[h_z,\overline{h_z}]}{\Xi(z)}
   =h_z\frac{\|h_z\|_2^2}{\Xi(z)},
\]
and so
\[
 \|R_{\D}(z)\|\geq\frac{\|u\|_2}{\|g\|_2}
 =\frac{\|h_z\|_2^2}{|\Xi(z)|}
 =\frac{\Xi(iy)}{|\Xi(z)|}.
\]

For the upper bound, recall that $U_z$ and hence its transpose are uniformly bounded on $L^2(\R;\C)$. Thus \eqref{inverse} yields that
\[
\begin{aligned}
 \|u\|_2&\leq C\|f\|_2+
 \frac{\|h_z\|_2^2}{|\Xi(z)|}\big(\|g\|_2+C\|f\|_2\big),\\
 \|v\|_2&\leq C\big(\|g\|_2+\|u\|_2\big).
\end{aligned}
\]
Substituting the first inequality into the second and using $\|h_z\|_2^2=\Xi(iy)$ proves the upper bound in \eqref{res}.

Now suppose $\lambda$ is a zero of order $m$ of $\Xi$. As $z\to\lambda$ we have
\[
 |\Xi(z)|\asymp |z-\lambda|^m,\qquad
 \Xi(iy)\longrightarrow\|h_\lambda\|_2^2>0.
\]
Consequently \eqref{res} implies that
\[
 \|R_{\D}(z)\|\asymp |z-\lambda|^{-m}.
\]
Thus $(z-\lambda)^m R_{\D}(z)$ is bounded in a punctured neighborhood of $\lambda$, and so extends holomorphically across $\lambda$ by the removable singularity theorem. Moreover, the lower bound in \eqref{res} ensures that the extension is nonzero at $\lambda$. Hence the resolvent has a pole of order exactly $m$.

\begin{samepage}
How does the order of the pole determine the size of the largest Jordan block? The key is to isolate the part of the resolvent responsible for the pole. Let $P_\lambda$ be the spectral projection onto the generalized eigenspace at $\lambda$, which is finite dimensional since $\D$ has compact resolvent. By the Riesz decomposition theorem, the resolvent on the complementary invariant subspace $\ker P_\lambda$ is holomorphic at $\lambda$. Thus the pole arises entirely from the restriction of $\D$ to the generalized eigenspace.
\par\nobreak
On this finite dimensional space write $\D=\lambda I+N_\lambda$, where $N_\lambda$ is nilpotent, say $N_\lambda^\ell=0$ and $N_\lambda^{\ell-1}\ne0$. Expanding $\big(N_\lambda-(z-\lambda)I\big)^{\!-1}$ there by a finite geometric series and adding the contribution from $\ker P_\lambda$, we obtain on $L^2(\R;\C^2)$
\begin{equation}\label{laurent}
 R_{\D}(z)=-\sum_{j=0}^{\ell-1}\frac{N_\lambda^jP_\lambda}{(z-\lambda)^{j+1}}+H_\lambda(z),
\end{equation}
where $H_\lambda(z)=R_{\D}(z)(I-P_\lambda)$ extends holomorphically across $\lambda$. Since $N_\lambda^{\ell-1}P_\lambda\ne0$, the pole has order $\ell$. By the Jordan canonical form of $N_\lambda$, the largest Jordan block also has size $\ell$. Thus the order of the pole equals the size of the largest Jordan block, and we have already shown that this order is $m$.
\par\end{samepage}

Finally, as we saw in deriving \(\eqref{primitive}\), every eigenfunction at \(\lambda\) is a multiple of \(Y_\lambda=(h_\lambda,v_\lambda)\). Thus the eigenspace is one dimensional. Each Jordan block at \(\lambda\) contributes one dimension to the eigenspace, and so there can be only one block. By the preceding argument, its size is \(m\).

\begin{remark}
The well known conjecture that all nontrivial zeros of $\zeta$ are simple is equivalent to the algebraic simplicity of every eigenvalue of $\D$.
\end{remark}

\begin{remark}
Assuming the Riemann hypothesis, the positive eigenvalues $0<\gamma_1\leq\gamma_2\leq\cdots$ of $\D$, counted with algebraic multiplicity, satisfy
\[
 \gamma_n\sim\frac{2\pi n}{\log n}
 \qquad\text{and}\qquad
 \gamma_{n+1}-\gamma_n\to0
 \qquad(n\to\infty).
\]
The first assertion follows by inverting the Riemann--von Mangoldt asymptotic $N_+(T)\sim (T\log T)/(2\pi)$ for the number of positive eigenvalues up to $T$ (see \eqref{countformula} in Section~\ref{count}). For the second, Goldston and Gonek \cite[Corollary~1, (1.10)]{GG} show under RH that $\gamma_{n+1}-\gamma_n\leq(\pi+o(1))/\log\log\gamma_n$.
\end{remark}

\section{Instability and completeness (proof of Theorem~\ref{main} continued)}\label{complete}

In Section~\ref{ends} we used the resolvent estimate \eqref{res} near each eigenvalue to determine its multiplicity. We now use the lower bound on the imaginary axis to rule out bounded similarity to a normal operator. After examining the sensitivity of simple eigenvalues to perturbations, we use the upper bound in \eqref{res} to prove completeness of the generalized eigenfunctions in $L^2(\R;\C^2)$.

\proofstep{No bounded similarity to a normal operator}%
Since $\Xi(iy)=\|h_{iy}\|_2^2>0$, the lower bound in \eqref{res} reads $\|R_{\D}(iy)\|\geq1$ for all real $y$. Suppose $\D=SNS^{-1}$, where $N$ is a normal operator on $L^2(\R;\C^2)$ and $S$ is a bounded operator on the same space with bounded inverse. Then $\sigma(N)=\sigma(\D)$ lies in the strip $|\im z|\leq\tfrac12$, since the nontrivial zeros of $\zeta$ lie in the critical strip. For $|y|>\tfrac12$, normality of $N$ gives, by the spectral theorem,
\[
 \|(N-iy)^{-1}\|
 =\frac{1}{\operatorname{dist}(iy,\sigma(N))}
 \leq\frac{1}{|y|-\tfrac12}.
\]
Consequently,
\[
 \|R_{\D}(iy)\|
 \leq\|S\|\,\|(N-iy)^{-1}\|\,\|S^{-1}\|
 \leq\frac{\|S\|\,\|S^{-1}\|}{|y|-\tfrac12},
\]
contradicting the lower bound as $|y|\to\infty$.

\proofstep{The spectral projection at a simple eigenvalue}%
The spectral projections illustrate how far $\D$ is from being selfadjoint. For a selfadjoint operator every nonzero spectral projection has norm one. For $\D$, as we now show, the projection norms at simple eigenvalues $\lambda$ grow at least exponentially in $|\re\lambda|$.

How sensitive is a simple eigenvalue to perturbations of $\D$? We shall measure its first order sensitivity by computing the norm of the spectral projection.

For any zero $\lambda$ of $\Xi$, interchange the components of $Y_\lambda=(h_\lambda,v_\lambda)$ to form the linear functional
\[
 L_\lambda(X)=[v_\lambda,f]+[h_\lambda,g]\qquad
 \text{for } X=(f,g)\in L^2(\R;\C^2).
\]
This choice makes $L_\lambda$ vanish on the range of $\D-\lambda$, since for $Y=(u,v)\in\operatorname{dom}\D$ transposition yields
\[
 L_\lambda\big((\D-\lambda)Y\big)
 =[(B-\lambda)v_\lambda+h_\lambda,u]+[(A-\lambda)h_\lambda,v]=0.
\]

By \eqref{tails} and the decay of $F$, $z\mapsto h_z$ is entire in $\V$. Differentiating $(A-z)h_z=0$ at $z=\lambda$ yields $(A-\lambda)\dot h_\lambda=h_\lambda$ with $\dot h_\lambda(x)=ixh_\lambda(x)$. Transposing $A-\lambda$ and differentiating $[h_z,h_z]=\Xi(z)$, we find
\begin{equation}\label{pairing}
 L_\lambda(Y_\lambda)=2[h_\lambda,v_\lambda]
 =2[\dot h_\lambda,(B-\lambda)v_\lambda]
 =-2[\dot h_\lambda,h_\lambda]=-\Xi'(\lambda).
\end{equation}

Now suppose that the zero $\lambda=a+ib$ is simple. Applying $L_\lambda$ to $(\D-z)R_{\D}(z)X=X$ gives $(\lambda-z)L_\lambda(R_{\D}(z)X)=L_\lambda(X)$. Then $\ell=1$ in \eqref{laurent}, and so $(\lambda-z)R_{\D}(z)$ tends to the spectral projection $P_\lambda$ as $z\to\lambda$. Thus $L_\lambda(P_\lambda X)=L_\lambda(X)$. Since $P_\lambda X$ is a multiple of $Y_\lambda$, we deduce from \eqref{pairing} that
\[
 P_\lambda X=Y_\lambda\frac{L_\lambda(X)}{L_\lambda(Y_\lambda)}
 =-Y_\lambda\frac{L_\lambda(X)}{\Xi'(\lambda)}.
\]
In the Hilbert space inner product, linear in the first variable, $L_\lambda$ is represented by $(\overline{v_\lambda},\overline{h_\lambda})$. Hence $\|L_\lambda\|=\|Y_\lambda\|_2$. By evenness and positivity of $F$,
\[
 \|h_\lambda\|_2^2=\Xi(ib)=\int_\R F(x)\cosh(2bx)\,dx\geq\Xi(0)>0.
\]
We therefore obtain
\begin{equation}\label{projection}
 \|P_\lambda\|=\frac{\|Y_\lambda\|_2\|L_\lambda\|}{|\Xi'(\lambda)|}
 =\frac{\Xi(ib)+\|v_\lambda\|_2^2}{|\Xi'(\lambda)|}
 \geq \frac{\Xi(0)}{|\Xi'(\lambda)|}.
\end{equation}

\paragraph{First order sensitivity.}
Let $E$ be a bounded operator on $L^2(\R;\C^2)$ with $\|E\|\leq1$. On a positively oriented circle $C$ isolating $\lambda$, the Neumann series for the resolvent of $\D+tE$ converges uniformly for small $|t|$. Hence the spectral projection
\[
 P(t)=-\frac{1}{2\pi i}\int_C(\D+tE-z)^{-1}\,dz
\]
depends analytically on $t$. It retains rank one since $\|P(t)-P_\lambda\|<1$ for small $|t|$, making each projection injective on the range of the other.

Thus $Y(t)=P(t)Y_\lambda$ is a nonzero eigenfunction for the eigenvalue $\lambda_E(t)$ near $\lambda$. Applying $L_\lambda$ to $(\D+tE)Y(t)=\lambda_E(t)Y(t)$ eliminates $(\D-\lambda)Y(t)$. Since $Y(0)=Y_\lambda$ and $L_\lambda(Y_\lambda)\ne0$ by \eqref{pairing}, we obtain
\[
 \frac{\lambda_E(t)-\lambda}{t}
 =\frac{L_\lambda(EY(t))}{L_\lambda(Y(t))}
 \longrightarrow\frac{L_\lambda(EY_\lambda)}{L_\lambda(Y_\lambda)}
 \qquad(t\to0).
\]

The vector $EY_\lambda$ can be any vector of norm at most $\|Y_\lambda\|_2$, since we can prescribe $E$ on the span of $Y_\lambda$ and set it equal to zero on the orthogonal complement. Hence the largest first order shift per unit perturbation is
\[
 \max_{\|E\|\leq1}|\lambda_E'(0)|
 =\frac{\|L_\lambda\|\|Y_\lambda\|_2}{|L_\lambda(Y_\lambda)|}
 =\|P_\lambda\|.
\]
For a selfadjoint operator the corresponding maximum is one, since the spectral projection is orthogonal.

To estimate the denominator in \eqref{projection}, write $\Xi(r+iy)=\xi(s)$ with $s=\tfrac12-y+ir$. Uniformly for $y$ in any fixed bounded interval, Stirling's formula for $\Gamma(s/2)$ and polynomial growth of $\zeta$ in vertical strips yield
\begin{equation}\label{decay}
 |\Xi^{(j)}(r+iy)|\leq C(1+|r|)^C e^{-\pi |r|/4}
 \qquad(|r|\geq1,\ j=0,1),
\end{equation}
where for $j=1$ we apply Cauchy's formula on a circle of fixed radius. Since $|b|<\tfrac12$, \eqref{projection} and \eqref{decay} with $j=1$ and $y=b$ imply
\[
 \|P_\lambda\|\geq c(1+|a|)^{-C}e^{\pi |a|/4}\qquad (|a|\geq1).
\]

\proofstep{Completeness and the growth of entire functions}%
To prove completeness of the generalized eigenfunctions of \(\mathcal D\), we must show that any vector \(G\in L^2(\mathbb R;\mathbb C^2)\) that is orthogonal to all of them must be the zero vector. The idea is to exploit the analyticity of the resolvent. As we explain below, orthogonality ensures that for each \(X\in L^2(\mathbb R;\mathbb C^2)\) the function
\[
p(z)=\langle R_{\mathcal D}(z)X,G\rangle
\]
extends to an entire function.

The following lemma, together with the resolvent estimate \(\eqref{res}\), will enable us to conclude that \(p\) is constant, from which we shall deduce that \(G=0\).

\begin{lemma}[A growth criterion for constancy]\label{growth}
Let $0\leq\nu<1$. If $p$ is entire and satisfies $|\Xi(z)p(z)|\leq C(1+|y|)^\nu\Xi(iy)$ for all $z=\tau+iy\in\C$, then $p$ is constant.
\end{lemma}

\begin{proof}
To prepare for an application of the Phragmén–Lindelöf theorem, we first show that \(p\) has order at most one. By the functional equation and Stirling's formula, $\log\Xi(iy)=O(|y|\log|y|)$ as $|y|\to\infty$. By \eqref{Fourier} we have $|\Xi(z)|\leq\Xi(iy)$, and so $\Xi$ and, by hypothesis, $\Xi p$ have order at most one. The same holds for their entire quotient $p$ by Levin's quotient theorem \cite[Lecture~2, Theorem~1, p.~13]{Lev}.

We next estimate $p$ near the imaginary axis. For $|y|\geq2$ put $\sigma=\tfrac12+|y|$. By the functional equation, conjugation and the Euler product,
\[
 \frac{\Xi(iy)}{|\Xi(z)|}
 =\frac{\xi(\sigma)}{|\xi(\sigma+i\tau)|}
 \leq \zeta(2)^2\frac{\Gamma(\sigma/2)}{|\Gamma((\sigma+i\tau)/2)|}.
\]
For $a\geq1$ and $b\in\R$ the gamma product yields
\[
 \frac{\Gamma(a)}{|\Gamma(a+ib)|}
 =\prod_{k\geq0}\left(1+\frac{b^2}{(a+k)^2}\right)^{\!1/2}
 \leq e^{b^2/a},
\]
since $\sum_{k\geq0}(a+k)^{-2}\leq2/a$. Taking \(a=\sigma/2\) and \(b=\tau/2\) and applying the hypothesis of the lemma, we obtain
\[
|p(z)|\leq C(1+|y|)^\nu e^{C\tau^2/|y|}
\qquad (|y|\geq2).
\]

To obtain a polynomial growth bound for \(p\) throughout the right half-plane, we apply the Phragmén–Lindelöf theorem to sectors approaching that half-plane. Consider the rays \(\arg z=\pm(\pi/2-\delta)\) with \(0<\delta\leq\pi/4\). There $\tau^2/|y|=\tau\tan\delta\leq2\delta\tau$. Thus
\[
 \left|\frac{p(z)}{(1+z)^\nu}e^{-2C\delta z}\right|\leq C_0
\]
on both rays, with $C_0$ independent of $\delta$ since the portions with $|y|<2$ lie in a fixed disk. Here the branch of $(1+z)^\nu$ is chosen to be real on the positive axis. The function inside the absolute value signs has order at most one, since its modulus is bounded by $|p(z)|$ throughout the sector. As the sector has opening $\pi-2\delta$, we can choose $1<\rho<\pi/(\pi-2\delta)$. Hence the Phragm\'en--Lindel\"of theorem \cite[Lecture~6, Theorem~1, p.~37]{Lev} extends the bound throughout the sector. Letting $\delta\downarrow0$ gives $|p(z)|\leq C_0(1+|z|)^\nu$ in the right half-plane. Applying the same argument to $p(-z)$ covers the left half-plane. Since \(\nu<1\), the entire function \(p\) has sublinear growth and hence is constant by the generalized Liouville theorem.
\end{proof}

\begin{proof}[Proof of completeness in Theorem~\ref{main}]
For $G$ as above and arbitrary $X\in L^2(\R;\C^2)$, consider $p(z)=\langle R_{\D}(z)X,G\rangle$. At each eigenvalue $\lambda$, the vectors $N_\lambda^jP_\lambda X$ in \eqref{laurent} all lie in the generalized eigenspace at $\lambda$. Since $G$ is orthogonal to this space, pairing with $G$ removes every pole. Hence $p$ extends to an entire function.

By Cauchy--Schwarz,
\[
 |p(z)|\leq\|R_{\D}(z)\|\,\|X\|_2\|G\|_2
 \qquad(z\notin\sigma(\D)).
\]
Applying the upper bound in \eqref{res}, multiplying by $|\Xi(z)|$ and using $|\Xi(z)|\leq\Xi(iy)$ from \eqref{Fourier}, we obtain
\[
 |\Xi(z)p(z)|\leq C\|X\|_2\|G\|_2\big(|\Xi(z)|+\Xi(iy)\big)
 \leq 2C\|X\|_2\|G\|_2\Xi(iy).
\]
By continuity the estimate holds throughout the plane. Hence $p$ is constant by Lemma~\ref{growth} with $\nu=0$.

The resolvent identity $R_{\D}(z)-R_{\D}(0)=zR_{\D}(z)R_{\D}(0)$ gives
\[
 0=p'(0)=\langle R_{\D}(0)^2 X,G\rangle,
\]
noting that $0$ belongs to the resolvent set since $\Xi(0)>0$. The range of \(R_{\mathcal D}(0)\) is \(\operatorname{dom}\mathcal D\), which is dense since it contains \(C_c^\infty(\mathbb R;\mathbb C^2)\). Hence for each \(X\in L^2(\mathbb R;\mathbb C^2)\) we can choose \(X_n\) such that \(R_{\mathcal D}(0)X_n\to X\). By continuity,
\[
R_{\mathcal D}(0)^2X_n\longrightarrow R_{\mathcal D}(0)X.
\]
Thus \(R_{\mathcal D}(0)^2\) also has dense range. Since \(G\) is orthogonal to this range, we conclude that \(G=0\).\end{proof}

\section{A simpler Dirac operator and a physical interpretation of the zeta zeros}\label{conjugation}

Can we remove the unbounded coefficient $q$ from \eqref{Dirac} and still recover the zeta zeros with their multiplicities? We shall conjugate $\D$ to a simpler Dirac operator whose only variable coefficient is Riemann's kernel $F$. In physical terms, its transfer matrix will tell us which waves pass through a medium without reflection.

\subsection{How conjugation puts Riemann's \texorpdfstring{$\Xi$}{Ξ} in the transfer matrix}

The price of removing $q$ is that the first component and its derivative are square integrable with respect to weight $F$, while the second component and its derivative are square integrable with respect to weight $F^{-1}$.

Put
\[
 \mathcal H_F=L^2(\R,F\,dx;\C)\oplus L^2(\R,F^{-1}\,dx;\C).
\]
Define the unitary operator
\[
 \mathcal W_F:\mathcal H_F\to L^2(\R;\C^2),
 \qquad \mathcal W_F(f,g)=(\sqrt F f,g/\sqrt F).
\]
We claim that
\[
 \D_F \coloneqq \mathcal W_F^{-1}\D\mathcal W_F=
 \begin{pmatrix}-i\partial_x&0\\ F(x)&i\partial_x\end{pmatrix},
 \qquad
 \operatorname{dom}\D_F=\{(f,g)\in\mathcal H_F:(f',g')\in\mathcal H_F\}.
\]

By $(\sqrt F)'=-q\sqrt F$ and the product rule for weak derivatives,
\[
 A(\sqrt F f)=-i\sqrt F f',\qquad B(g/\sqrt F)=ig'/\sqrt F .
\]
By maximality of $A$ and $B$, for $(f,g)\in\mathcal H_F$ we have
\[
\begin{aligned}
 \sqrt F f\in\V &\quad\Longleftrightarrow\quad f'\in L^2(\R,F\,dx;\C),\\
 g/\sqrt F\in\V &\quad\Longleftrightarrow\quad g'\in L^2(\R,F^{-1}\,dx;\C).
\end{aligned}
\]
These identities establish both the displayed formula for $\D_F$ and its domain. The coupling imposes no additional restriction, since multiplication by $F$ is an isometry of the first weighted space onto the second.

By unitary equivalence, $\D_F$ inherits the spectrum and Jordan block structure of $\D$.

Where does $\Xi$ enter? Before imposing square integrability, write $f=e^{izx}a$ and $g=e^{-izx}b$. The equation for $\D_F$ reduces to $a'=0$ and $b'=iF(x)e^{2izx}a$. By the decay of $F$, both amplitudes have limits at each end. Integration gives the transfer matrix
\begin{equation}\label{transfer}
 \begin{pmatrix}a(+\infty)\\ b(+\infty)\end{pmatrix}
 =\begin{pmatrix}1&0\\ i\Xi(z)&1\end{pmatrix}
 \begin{pmatrix}a(-\infty)\\ b(-\infty)\end{pmatrix}.
\end{equation}
For an eigenfunction normalized by $u=h_z$, we have $(f,g)=\mathcal W_F^{-1}(u,v)$ and hence $a=1$ and $b=h_zv$. Thus $b$ vanishes at both ends by Section~\ref{ends}, forcing $\Xi(z)=0$.\footnote{Lunyov and Malamud \cite[proof of Proposition~6.2]{LM} give a finite interval analogue of this construction in a study of completeness unrelated to the Riemann zeta function. By requiring the second component to vanish at both endpoints of $[0,1]$, they realize the zeros of $\int_0^1 t e^{-izt}\,dt$ as Dirac eigenvalues.}

\subsection{Critical line zeros as reflectionless frequencies}

At which frequencies does a wave sent in from the left produce no reflected wave? Consider two waves $U$ and $V$ traveling in opposite directions at unit speed, governed by
\[
 \partial_t U+\partial_x U=0,\qquad
 \partial_t V-\partial_x V=F(x)U.
\]
The medium is active, since the rightward wave \(U\) drives the leftward wave \(V\) via the forcing term \(FU\) without itself being attenuated.

For angular frequency $z>0$ write
\[
 U(x,t)=f(x)e^{-izt}=a(x)e^{-iz(t-x)},\qquad
 V(x,t)=i g(x)e^{-izt}=i b(x)e^{-iz(t+x)}.
\]
After substitution, the equations read $-if'=zf$ and $Ff+ig'=zg$. For a unit incident wave from the left and no incident wave from the right we have $a(-\infty)=1$ and $b(+\infty)=0$. By \(\eqref{transfer}\) the transmitted amplitude at \(+\infty\) is \(1\). Denoting the reflection coefficient by \(\mathcal R(z)\), we obtain
\[
\boxed{\mathcal R(z)\coloneqq ib(-\infty)=\Xi(z).}
\]
Thus \emph{the reflected wave vanishes at $-\infty$ if and only if $\tfrac12+iz$ is a zero of the Riemann zeta function.} Every part of the medium generates a leftward wave, yet at a zero of \(\Xi\) these waves interfere destructively and no reflected wave emerges from the medium as a whole.

At a positive real zero of order $m$ of $\Xi$, the reflected intensity $|\mathcal R(z)|^2$ vanishes to order $2m$.

\emph{Note.} Berry \cite[(2.3)]{Be} used the same kernel, scaled as $F(u/2)/2$, to predict dark directions in a radiation pattern. Yu, Piao and Park \cite[(5)]{YPP} related zeta zeros to reflectionless wavelengths in the first Born approximation. Here the absence of feedback makes the reflection formula exact.

\section{Zeta zeros as eigenvalues of a scalar first order operator (Theorem~\ref{scalarthm})}\label{scalar}

Do we really need a system of two differential equations to obtain the Riemann zeta zeros as eigenvalues? As we show in Theorem~\ref{scalarthm} below, a single first order differential equation suffices, at the cost of imposing one integral condition on the domain of the scalar operator. We thus recover the same spectrum as $\D$, with the same algebraic multiplicities.

Recall that the eigenvalue equation for $\D$ reads
\[
 (A-z)u=0,\qquad (B-z)v=-u.
\]
The first equation involves only $u$ and admits a nonzero solution $u=h_z$ in $\V$ for every $z\in\C$. The role of the second equation is to select the desired eigenvalues by imposing the condition
\[
 \int_\R u^2\,dx=0,
\]
as we saw in deriving \eqref{primitive}.

One might therefore hope to obtain the desired scalar operator simply by restricting the domain of $A$ to functions satisfying this integral condition. Unfortunately, the condition fails to define a linear subspace of $\V$. To see why, suppose $\Xi(z)=0$. Then $h_z$ and $h_{-z}$ both satisfy the condition, whereas their sum does not, since
\[
 \int_\R (h_z+h_{-z})^2\,dx=\Xi(z)+2\Xi(0)+\Xi(-z)=2\Xi(0)>0,
\]
using that $h_zh_{-z}=F$ and $\Xi(z)=\Xi(-z)=0$.

The way around this difficulty is to take
\[
 w=u^2
\]
as the new unknown. The integral condition becomes linear, and remarkably the differential equation \emph{remains} linear too. Indeed, since $u'=(iz-q)u$, we have
\[
 w'=2uu'=2(iz-q)w,
\]
or equivalently
\[
 -\frac i2 w'-iqw=zw.
\]
We are thus led to define the scalar operator
\begin{equation}\label{scalarop}
 \boxed{\displaystyle Tw=-\frac i2 w'-iqw},\qquad
 \operatorname{dom}T=\{w\in\V:\ell(w)=0\},\qquad
 \ell(w)\coloneqq\int_\R w(x)\,dx .
\end{equation}
Recall that the potential $q=-F'/(2F)$ is determined by Riemann's Fourier kernel $F$.

Does eliminating the coupling from $\D$ restore symmetry? The imaginary potential alone prevents symmetry of the scalar operator $T$, as we now see. Choose a nonzero real-valued $w\in C_c^\infty(\R)$ of integral zero supported where $q>0$. Then $w\in\operatorname{dom}T$ and integration by parts yields $\langle Tw,w\rangle=-i\int_\R q(x)w(x)^2\,dx$. This nonzero imaginary value is incompatible with symmetry, which would require \(\langle Tw,w\rangle=\langle w,Tw\rangle=\overline{\langle Tw,w\rangle}\).

Notice that for $u=h_z$ the new unknown is precisely the integrand in Riemann's Fourier formula \eqref{Fourier},
\[
 w_z(x)\coloneqq h_z(x)^2=F(x)e^{2izx},
\]
and hence $\ell(w_z)=\Xi(z)$. Figure~\ref{scalarplots} shows $w_\gamma$ and its primitive for the first three positive eigenvalues $\gamma$.

\begin{figure}[p]
\capstart
\centering
\definecolor{ink}{RGB}{24,39,56}
\definecolor{realcurve}{RGB}{0,85,170}
\definecolor{imagcurve}{RGB}{183,66,0}
\definecolor{area}{RGB}{182,208,235}
\definecolor{trace}{RGB}{0,105,92}


\makeatletter
\long\def\@makecaption#1#2{%
  \vskip\abovecaptionskip
  \UseTaggingSocket{caption/begin}{\@current@float@struct}%
  \UseTaggingSocket{caption/label/begin}%
  \UseSocket{caption/label}{#1}%
  \UseTaggingSocket{caption/label/end}%
  \UseTaggingSocket{para/begin}%
  #2\par
  \UseTaggingSocket{caption/end}%
  \vskip\belowcaptionskip}
\makeatother
\caption[Scalar eigenfunctions at the first three positive eigenvalues]{\small
Scalar eigenfunctions at the first three positive eigenvalues.
\textit{What brings the green curve back to the origin?}
Imagine tracing it with a pen. As $x$ runs from $-\infty$ to $+\infty$, the tip moves with velocity $w_\gamma(x)$.
Its vertical velocity, the dashed curve on the left, is odd. Hence for every real $\gamma$ the pen returns to its starting height. Does it also return to its starting point? The answer lies in the shaded areas. Since $w_\gamma=u_\gamma^2$, squaring the first Dirac component turns a balance of norms into a balance of areas. The net horizontal displacement is
\[
 \Xi(\gamma)=\int_{\R}\re w_\gamma(x)\,dx
 =\|\re u_\gamma\|_2^2-\|\im u_\gamma\|_2^2 .
\]
The pen returns to the origin precisely when the areas above and below the axis balance over the whole real line.
\par\smallskip
The loops grow tighter as $\gamma$ gets larger, yet all three curves have \emph{exactly the same length}, because the pen moves at speed $|w_\gamma(x)|=F(x)$, so that in each case it travels a distance $\int_{\R} F(x)\,dx=\Xi(0)$.
\par\smallskip
The primitives were computed by Gauss--Legendre quadrature from the left, without requiring the curves to close up.}\label{scalarplots}
\end{figure}

\begin{theorem}[A scalar first order operator with one integral condition]\label{scalarthm}
The operator $T$ is closed and densely defined in $L^2(\R;\C)$, has compact resolvent and commutes with $\PT$. Its spectrum consists exactly of the zeros of $\Xi$. If \(\lambda\) is a zero of order \(m\), then \(T\) has exactly one Jordan block at \(\lambda\), of size \(m\), with Jordan chain
\[
w_{\lambda,j}(x)\coloneqq\frac{1}{j!} (2ix)^j F(x)e^{2i\lambda x},
\qquad 0\leq j<m.
\]
As \(\lambda\) ranges over the zeros of \(\Xi\), these chains span a dense subspace of \(L^2(\mathbb R;\mathbb C)\). No bounded similarity takes \(T\) to \(\D\) or to a normal operator.
\end{theorem}

\begin{proof}
\leavevmode\pdfbookmark[2]{Closedness, density of the domain and PT symmetry}{scalar-domain}%
\textbf{Closedness, density of the domain and $\PT$ symmetry.}\quad
Write \(\widetilde{T}\) for the operator given in \eqref{scalarop} but without the integral-zero condition. Since $2\widetilde{T}=-i(\partial_x+2q)$ is just the operator \(A\) from Section~\ref{ends} with \(q\) replaced by \(2q\), one finds that $\V$ is the maximal domain for $\widetilde{T}$ and that the graph norm is equivalent to $\|\cdot\|_{\V}$. We want to show that imposing the integral-zero condition preserves closedness of the operator. By \eqref{tails} and Cauchy--Schwarz,
\[
 \|w\|_1\leq\|(1+q^2)^{-1/2}\|_2 \,
          \big(\|w\|_2^2+\|qw\|_2^2\big)^{\!1/2} .
\]
Hence $|\ell(w)|\leq\|w\|_1\leq C\|w\|_{\mathcal V}$, and so \(\ell\) is continuous in the graph norm of \(\widetilde T\). Consequently, \(\operatorname{dom}T=\ker\ell\) is a closed subspace of \(\mathcal V\) and is therefore complete in the graph norm. Thus \(T\) is closed. For density, fix $\varphi\in C_c^\infty(\R;\C)$ of integral one. For each $f\in C_c^\infty(\R;\C)$, the function $f(x)-\ell(f)R^{-1}\varphi(x/R)$ belongs to $\operatorname{dom}T$ and converges to $f$ in $L^2(\R;\C)$ as $R\to\infty$. Next, since \(\ell(\mathcal{PT}w)=\overline{\ell(w)}\), the integral-zero condition is preserved by \(\mathcal{PT}\). The reality and oddness of \(q\) ensure that \(\mathcal{PT}\) preserves \(\mathcal V\) and that \(T\mathcal{PT}w=\mathcal{PT}Tw\) for all \(w\in\operatorname{dom}T\). Thus $T$ commutes with $\PT$.

\tagtool{sec-add-grouping=false}
\proofstep{How the integral condition selects the eigenvalues}%
Let \(z\in\mathbb C\). Since \(h_z\in\mathcal V\) is bounded, we find that \(w_z=h_z^2\) also belongs to \(\mathcal V\), which is the domain of \(\widetilde T\). The equation \((\widetilde T-z)w=0\) reads \(w'=2(iz-q)w\), or equivalently \((e^{2Q-2izx}w)'=0\). Thus the general solution is \(w=Ce^{-2Q(x)+2izx}=Cw_z\), and so every complex number is an eigenvalue of \(\widetilde T\). Since \(\ell(w_z)=\Xi(z)\) by \(\eqref{Fourier}\), the eigenvalues of \(T\) are precisely the zeros of \(\Xi\).

\proofstep{Construction and compactness of the resolvent}%
We first construct a right inverse \(V_z\) for \(\widetilde T-z\). Put \(y=\im z\) and take \(x_0=x_0(y)\) as in Section~\ref{ends}, so that \(q(x_0)=-y\). For \(f\in L^2(\R;\C)\) define
\[
 (V_z f)(x)=2i w_z(x)\int_{x_0}^x\frac{f(s)}{w_z(s)}\,ds .
\]
Since \(w_z=h_z^2\), squaring the kernel estimate for \(U_z\) from Section~\ref{ends} yields, for \(s\) between \(x_0\) and \(x\),
\[
\left|\frac{w_z(x)}{w_z(s)}\right|
=\left|\frac{h_z(x)}{h_z(s)}\right|^2
\leq e^{-|x-s|^2+2M|x-s|}.
\]
Since the majorant is integrable as a function of \(x-s\), Young's inequality yields \(\|V_z\|\leq C\) uniformly in \(z\). Now put \(w=V_zf\). Differentiation gives $(\widetilde T-z)w=f$ in the sense of distributions. Since \(w\) and \(\widetilde Tw=f+zw\) both belong to \(L^2(\mathbb R;\mathbb C)\), maximality of the domain of \(\widetilde T\) implies that \(w\in\mathcal V\). Further, the graph estimate yields
\[
\|w\|_{\mathcal V}
\leq C\big(\|w\|_2+\|f+zw\|_2\big)
\leq C_z\|f\|_2.
\]
Thus \(V_z:L^2(\mathbb R;\mathbb C)\to\mathcal V\) is a bounded right inverse for \(\widetilde T-z\), for each fixed \(z\).

We now return to \(T\) by imposing the integral-zero condition. The general solution of \((\widetilde T-z)w=f\) is
\[
w=V_zf+aw_z,\qquad a\in\mathbb C.
\]
For \(w\) to belong to \(\operatorname{dom}T\) we require
\[
0=\ell(w)=\ell(V_zf)+a\Xi(z).
\]
If \(\Xi(z)\ne0\), this condition determines \(a\) uniquely, yielding
\[
(T-z)^{-1}f=w=V_zf-w_z\frac{\ell(V_zf)}{\Xi(z)}.
\]
The formula shows that $(T-z)^{-1}$ maps $L^2(\R;\C)$ boundedly into $\V$, since $V_z$ does, $\ell$ is continuous on $\V$ and $w_z\in\V$. The compact embedding $\V\hookrightarrow L^2(\R;\C)$ therefore implies that the resolvent is compact.

We have thus shown that every \(z\) for which \(\Xi(z)\ne0\) belongs to the resolvent set. Consequently, the spectrum of \(T\) consists exactly of the zeros of \(\Xi\).

\proofstep{Zero orders and Jordan chains}%
The superexponential decay of $F$ and the growth estimate \eqref{tails} for $q$ allow us to differentiate $w_z=F e^{2izx}$ in $\V$, as we now explain. For $|z|\le R$, the functions $w_z$, $\partial_x w_z$ and $qw_z$ and their first $z$ derivatives are bounded in modulus by $C_R(1+|x|)(1+|q|)F e^{2R|x|}$, which belongs to $L^2(\R;\C)$. Thus $z\mapsto w_z$ is entire in $\V$ by dominated convergence.

At a zero $\lambda$ of order $m$, the functions $w_{\lambda,j}$ in Theorem~\ref{scalarthm} are the first $m$ Taylor coefficients of $w_z$. Extending the notation to all $j\geq0$, we have
\[
 w_{\lambda,j}=\frac{1}{j!}\left.\frac{\partial^j w_z}{\partial z^j}\right|_{z=\lambda}.
\]
Differentiating $j$ times with respect to $z$ in the identities $\ell(w_z)=\Xi(z)$ and $(\widetilde T-z)w_z=0$, setting $z=\lambda$ and dividing by $j!$, we obtain
\[
 \ell(w_{\lambda,j})=\frac{\Xi^{(j)}(\lambda)}{j!}\qquad \text{and} \qquad
 (\widetilde{T}-\lambda)w_{\lambda,j}=w_{\lambda,j-1}\quad(j\geq1).
\]
Since $\lambda$ is a zero of order $m$, the first identity shows that $w_{\lambda,0},\ldots,w_{\lambda,m-1}$ satisfy the integral-zero condition and hence belong to $\operatorname{dom}T$. We may therefore replace $\widetilde{T}$ by $T$ in the second identity for $1\leq j<m$. Since $w_{\lambda,0}=w_\lambda$ is an eigenfunction, these functions form a Jordan chain of length $m$. It cannot extend since every solution of $(\widetilde{T}-\lambda)w=w_{\lambda,m-1}$ equals $w_{\lambda,m}+Cw_{\lambda,0}$ and has integral $\Xi^{(m)}(\lambda)/m!\ne0$. Further, the eigenspace is one dimensional, and so the block is unique.

\proofstep{Completeness of the Jordan chains}%
How can a collection of functions, each of integral zero, span a dense subspace of $L^2(\R;\C)$? After all, integrating any of these functions against the constant function $1$ gives zero. The saving grace is that the constant function $1$ does not belong to $L^2(\R;\C)$. As we shall show, any function in $L^2(\R;\C)$ that is orthogonal to all the Jordan chains must be constant, and hence zero.

We follow the strategy used to prove completeness in Theorem~\ref{main}, with the simplification that the explicit formulas for the Jordan chains enable us to dispense with the resolvent. Suppose $G\in L^2(\R;\C)$ is orthogonal to all the Jordan chains. We apply Lemma~\ref{growth} to the function
\[
 p(z)=\frac{\langle w_z,G\rangle}{\Xi(z)}.
\]
At each zero $\lambda$ of $\Xi$ of order $m$, the first $m$ Taylor coefficients of the numerator, $\langle w_{\lambda,j},G\rangle$ for $0\leq j<m$, vanish by orthogonality. Thus $p$ extends to an entire function. To check the growth hypothesis, use $|h_z|=h_{iy}$ and the graph estimate \eqref{graph} applied to $Ah_{iy}=iyh_{iy}$ to obtain
\[
 \|h_{iy}\|_\infty^2\leq 2\|h_{iy}\|_2\|h_{iy}'\|_2
 \leq C(1+|y|)\Xi(iy),\qquad
 \|w_z\|_2\leq\|h_{iy}\|_\infty\|h_{iy}\|_2
 \leq C(1+|y|)^{1/2}\Xi(iy).
\]
Hence $|\Xi(z)p(z)|\leq C_G(1+|y|)^{1/2}\Xi(iy)$ and so $p(z)\equiv a$ by Lemma~\ref{growth} with $\nu=1/2$. By \eqref{Fourier}, the identity $\langle w_z,G\rangle=a\Xi(z)$ for all real $z$ means that the Fourier transform of the integrable function $F(\overline G-a)$ vanishes identically. Fourier uniqueness and positivity of $F$ imply that $G$ is constant almost everywhere. Hence $G=0$, since the only square integrable constant on the real line is zero.

\proofstep{Not similar to normal}%
As we saw in Section~\ref{complete}, bounded similarity to a normal operator would imply that the resolvent remains uniformly bounded whenever $z$ stays a fixed positive distance from the spectrum. We shall contradict this conclusion on the line $z=r+i$, which stays at least $1/2$ from the spectrum since $\sigma(T)$ lies in the strip $|\im z|<1/2$.

How can we construct approximate eigenfunctions so far from the spectrum? Recall that $w_z$ satisfies the differential equation $(\widetilde{T}-z)w_z=0$ exactly, and fails to be an eigenfunction of $T$ only because $\ell(w_z)=\Xi(z)\ne0$. Yet this integral tends exponentially to zero as $r\to\infty$, by \eqref{decay} with $j=0$ and $y=1$. We can therefore satisfy the integral-zero condition by a small correction.

With $\varphi$ of integral $1$ as chosen at the beginning of the proof, put $f_r=w_z-\Xi(z)\varphi$.
Then $\ell(f_r)=0$ and hence $f_r\in\operatorname{dom}T$. Since \(w_i=|w_z|\), the reverse triangle inequality yields
\[
\big|\|f_r\|_2-\|w_i\|_2\big|
\leq|\Xi(z)|\,\|\varphi\|_2\longrightarrow0,
\]
and hence \(\|f_r\|_2\to\|w_i\|_2>0\) as $r \to \infty$. On the other hand,
\[
 \|(T-z)f_r\|_2=|\Xi(z)|\,\|(\widetilde{T}-z)\varphi\|_2\longrightarrow0,
\]
since the second factor grows at most linearly in $r$. Consequently,
\[
 \|(T-z)^{-1}\|\geq\frac{\|f_r\|_2}{\|(T-z)f_r\|_2}\longrightarrow\infty,
\]
giving the desired contradiction.

\proofstep{Not similar to the Dirac operator}%
Could a bounded change of variables turn $T$ into $\D$, given that their eigenvalues and Jordan block sizes agree? We shall see that their resolvent norms grow at different rates on the same line $z=r+i$.

The inclusion $\V\hookrightarrow L^1(\R;\C)$ is compact by local compactness in $L^2(\R;\C)$ and the first inequality of this proof restricted to $|x|>R$, where the first factor tends to zero. Thus $V_i$ maps the unit ball into a relatively compact subset of $L^1(\R;\C)$. The Riemann--Lebesgue lemma holds uniformly there by a finite $\varepsilon$-net argument. Put $(M_r f)(x)=e^{2irx}f(x)$. Since $V_z$ and $V_i$ use the same lower limit $x_0(1)$, we obtain
\[
 V_z=M_r V_i M_{-r},\qquad \|\ell V_z\|=\|\ell M_r V_i\|\longrightarrow0 .
\]
Since $\|V_z\|=\|V_i\|$, $\|w_z\|_2=\|w_i\|_2$ and $\Xi(z)\to0$, the resolvent formula gives $|\Xi(z)|\,\|(T-z)^{-1}\|\to0$. Combining this limit with the lower bound in \eqref{res} yields
\[
 \frac{\|(T-z)^{-1}\|}{\|R_{\D}(z)\|}\longrightarrow0\qquad (z=r+i,\ r\to\infty).
\]
A bounded similarity would keep this ratio bounded away from zero.
\end{proof}

\paragraph{Is the change of coefficient necessary?}
Could we have kept $A$ and chosen a more ingenious linear condition? The next proposition rules out that possibility and shows that for $\widetilde{T}$ the integral condition determines the only possible domain. Since each eigenspace is one dimensional, the correct algebraic multiplicities require chains of the prescribed lengths.

\begin{prop}[Uniqueness of the scalar domain]\label{rigidity}
Suppose $S$ is a proper closed restriction of either $A$ or $\widetilde{T}$. If at every zero of $\Xi$ the operator $S$ admits a Jordan chain of length equal to the order of the zero, then $S=T$.
\end{prop}

\begin{proof}
For $L=A$ or $\widetilde{T}$ let $k_z=h_z$ or $w_z$, respectively. Division by $k_z$ reduces $L-z$ to a constant multiple of differentiation, and every polynomial times $k_z$ belongs to $\V$. Thus at a zero $\lambda$ of order $m$,
\[
 \ker(L-\lambda)^m=\{k_\lambda P:P\text{ is a polynomial of degree less than }m\}.
\]
The assumed chain spans this $m$-dimensional kernel, which therefore lies in $\operatorname{dom}S$.

To pass from completeness to density in the graph norm, observe that for either $\D$ or $T$ the inverse maps the ambient space continuously onto the domain and each root space onto itself. Thus by Theorems~\ref{main} and~\ref{scalarthm} the root vectors span a dense subspace of the respective domain in its graph norm.

If $L=A$, the kernels above contain the first components of the Dirac root vectors. Their span is therefore dense in $\V$. Since $\operatorname{dom}S$ is closed in the graph norm of $A$, we would have $S=A$, contradicting properness.

If $L=\widetilde{T}$, the kernels are exactly the spans of the scalar chains. Thus $\operatorname{dom}S$ contains $\operatorname{dom}T$. Since the latter has codimension one in $\V$, properness forces $S=T$.
\end{proof}

\subsection*{Earlier scalar problems}\pdfbookmark[2]{Earlier scalar problems}{earlier}

\paragraph{Same eigenvalues, different spectra.}
In logarithmic coordinates \(t=e^x\), Yakaboylu’s potential remains bounded at the left end, since \(\mu(e^x)\to-1\) as \(x\to-\infty\) \cite[(21)--(23)]{Y}. In our problem the potential grows in modulus at both ends, enabling us to establish compactness of the resolvent and hence to rule out any spectrum other than eigenvalues.

As in our scalar problem, a single integral condition in Yakaboylu's first order problem \cite[Theorem~3.3, (39)--(42)]{Y} selects the zeros of \(\Xi\) as eigenvalues. Yet his residual spectrum contains the half-plane $\im z<-1$ in his sign convention \cite[Remark~3.6]{Y}. Thus even under RH Yakaboylu’s spectrum contains nonreal points. For our operator \(T\), however, reality of the full spectrum is equivalent to RH by Theorem~\ref{scalarthm}.

\section{A sharp transition under an imaginary linear potential}\label{flow}

How much of the reality of the spectrum can $\PT$ symmetry explain? Theorem~\ref{transition} below shows that an imaginary linear potential preserves the symmetry as the spectrum undergoes a sharp transition. Proposition~\ref{instability} shows how a small bounded perturbation can place an eigenvalue off the real axis. Theorem~\ref{many} shows that a sharp transition at zero does not guarantee simplicity.

\begin{theorem}[The de Bruijn--Newman transition in the Dirac potential]\label{transition}
For real $t$ put $\D(t)=\D+itxI$ on the original domain. Each operator is $\PT$-symmetric with compact resolvent. If RH holds, then
\[
 \sigma(\D(t))\subset\R\qquad\Longleftrightarrow\qquad t\geq0.
\]
For every negative $t$ there are nonreal eigenvalues even without assuming RH.
\end{theorem}

\begin{proof}
Replacing $Q$ by $Q-tx^2/2$ replaces $q$ by the odd function $q_t(x)=q(x)-tx$. For fixed $t$ the domain is unchanged since $|x|=o(|q(x)|)$ at both ends. By \eqref{tails}, $|q_t'|/q_t^2\to0$ and $q_t'\to+\infty$ at both ends. The first limit yields the graph estimates of Section~\ref{ends}, while the second ensures that $\int_\R[1-q_t'(x)]_+\,dx$ is finite, as required for the uniform right inverse. Thus the same argument gives compact resolvent for $\D(t)$ and identifies its eigenvalues as the zeros of
\[
 \Xi_t(z)\coloneqq\int_\R F(x)e^{tx^2+2izx}\,dx=8H_t(2z)
\]
in the notation of Rodgers and Tao \cite[(1)--(4)]{RT}. Here $F=4\Phi$ for their kernel $\Phi$, and evenness supplies the other factor of two. Since $\Xi_t(0)>0$, zero remains in the resolvent set. By the de Bruijn--Newman theorem \cite[Section 1]{RT} all zeros are real exactly when $t\geq\Lambda$. Rodgers and Tao proved $\Lambda\geq0$, while RH implies $\Lambda\leq0$.
\end{proof}

Differentiating under the integral, we find $\partial_t\Xi_t=-\Xi_t''/4$, and so a simple zero $z(t)$ satisfies $z'(t)=\Xi_t''(z(t))/(4\Xi_t'(z(t)))$. For real zeros we recover the formula of Csordas, Smith and Varga \cite[Lemma~2.1]{CSV} rescaled to frequency $2z$.

Can we test RH by following only the real eigenvalues of $\D(t)$?

\begin{prop}[A test for reality by collisions]\label{collision}
RH holds if and only if, for every $t>0$, each real eigenvalue of $\D(t)$ is algebraically simple. Equivalently, every eigenfunction $(u,v)$ at such an eigenvalue must satisfy
\[
 \int_\R u(x)v(x)\,dx\ne0 .
\]
\end{prop}

\begin{proof}
If RH fails, then $\Xi_0=\Xi$ has a nonreal zero and so $\Lambda>0$. Also $\Lambda\leq1/2$ by de Bruijn's theorem \cite[Theorem 3.2]{P}. Using D.~H.~J. Polymath's estimate \cite[Theorem 1.5(i)]{P}, Planat and Raymond \cite[Lemma 9.2]{PR} show that $H_\Lambda$ then has a multiple real zero. Hence so does $\Xi_\Lambda(z)=8H_\Lambda(2z)$.

Conversely, a multiple real zero of $H_t$ implies $t\leq\Lambda$ by Csordas, Smith and Varga \cite[Lemma~2.2]{CSV}. Thus RH excludes such a zero at any positive time.

By Section~\ref{ends} the order of the zero equals the size of the Jordan block. At a real eigenvalue $\lambda$ take $u=h_\lambda e^{tx^2/2}$. Then \eqref{pairing} for $F(x)e^{tx^2}$ gives $2\int_\R uv\,dx=-\Xi_t'(\lambda)$. Rescaling preserves nonvanishing.
\end{proof}

Proposition~\ref{collision} leaves simplicity at time zero open. We have no direct proof that the integral cannot vanish at positive times.

\paragraph{The same perturbation of the imaginary cubic.}
The 1998 paper of Bender and Boettcher \cite{BB} sparked much of the modern interest in $\PT$ symmetry. For the oscillator
\[
 \mathcal C_a=-\frac{d^2}{dx^2}+ix^3+iax \quad\text{on } L^2(\R;\C)
\]
they reported numerical evidence for a positive spectrum at $a=1$. Delabaere and Trinh \cite{DT} studied collisions as $a$ varies. Dorey, Dunning and Tateo \cite[Appendix B]{DDT} proved positivity and reality for the pure cubic $a=0$. Building on their method, Shin \cite[Corollary~3]{Sh} proved that the eigenvalues are indeed all real and positive for every $a\geq0$, even with an added real multiple of $x^2$.

The parallel with Section~\ref{complete} extends to instability. For $\mathcal C_0$, Siegl and Krej\v{c}i\v{r}\'ik \cite{SK} proved completeness and ruled out bounded similarity to a selfadjoint operator. For $\mathcal C_a$ with $a\geq0$, Henry \cite[Theorem 1.1]{He} proved exponential growth of the spectral projection norms. The transition in Theorem~\ref{transition} comes from the heat flow.

\begin{prop}[Placing a nonreal eigenvalue]\label{instability}
Fix $\eta>0$. For all sufficiently large $T$ there is a real odd analytic function $r_T$ such that $\D-ir_T I$ has eigenvalue $T+i\eta$. For each fixed integer $j\geq0$,
\[
 \|r_T^{(j)}\|_\infty\leq C_{\eta,j}(1+T)^{C_{\eta,j}}e^{-\pi T/4}.
\]
\end{prop}
\begin{proof}
Put $b(x)=1+\alpha\cos(2Tx)+\beta\tanh(x)\sin(2Tx)$ with real $\alpha,\beta$. Evaluate $\int_\R b(x)F(x)e^{2izx}\,dx$ at $z=T+i\eta$. The coefficients of $\alpha,\beta$ tend respectively to
\[
 \frac12\int_\R F(x)e^{-2\eta x}\,dx,\qquad
 \frac i2\int_\R F(x)e^{-2\eta x}\tanh x\,dx
\]
by the Riemann--Lebesgue lemma. The first limit is positive. Pairing $x$ with $-x$ shows that the second is purely imaginary and nonzero. Thus we can make the transform vanish with $|\alpha|+|\beta|\leq C_\eta|\Xi(T+i\eta)|$. By \eqref{decay} with $j=0$ and $y=\eta$, $b\to1$ uniformly on each strip $|\im x|\leq c<\pi/8$, since the trigonometric factors grow at most as $e^{2cT}$.

Replacing $F$ by $bF$ adds $r_T=-b'/(2b)$ to $q$. This function is real and odd on $\R$. The bounds follow by differentiating the formula for $b$. By Section~\ref{ends}, $T+i\eta$ is now an eigenvalue.
\end{proof}

\subsection{Are Riemann zeros simple? What analytic potentials can and cannot tell us}

Under RH, how do the nonreal eigenvalues of $\D(t)$ disappear as $t$ increases to zero? If all zeros of $\Xi$ are simple, the nonreal eigenvalues must escape every compact set. Otherwise along some sequence $t_j\uparrow0$ a nonreal eigenvalue and its conjugate would converge to the same real zero. Since $\Xi_{t_j}\to\Xi$ locally uniformly, Rouch\'e's theorem would give a multiple zero there.

Could the transition at $t=0$ itself rule out a collision at finite height? The next theorem shows that analytic potentials arbitrarily close to ours can have the same transition with arbitrarily long Jordan chains.

\begin{samepage}
\begin{theorem}[Arbitrarily long Jordan chains for one nearby potential]\label{many}
There exists $a>0$ with the following property. If $\varepsilon,R>0$, then one can find an odd holomorphic function $r$, real on $\R$, with
\[
 \sup_{|\im w|<a} e^{4|\re w|}|r(w)|<\varepsilon,
\]
such that for every integer $m\geq2$ the operator $\D-irI$ has a Jordan block of size $m$ at each of two real eigenvalues $\pm\beta_m$. The spectrum, including multiplicities, is unchanged outside disjoint intervals in $\{\lambda\in\R:|\lambda|>R\}$ of total length less than $\varepsilon$. Each interval retains its total multiplicity. The same holds for the scalar operator $T-ir$.
\par\nopagebreak
If RH holds, then the transition still occurs at time zero, in the sense that
\[
 \sigma(\D(t)-irI)\subset\R\qquad\Longleftrightarrow\qquad t\geq0 .
\]
\end{theorem}
\end{samepage}

\begin{proof}
Only the last assertion assumes RH. We change the kernel $K=Fb$ in steps, starting with $b=1$. Each $b$ will be even, real on $\R$ and bounded and holomorphic in a fixed strip about $\R$.

\tagtool{sec-add-grouping=false}
\paragraph{Moving one pair of zeros.}
Suppose $\alpha>0$ is a zero of $\widehat K(z)=\int_\R K(x)e^{2izx}\,dx$. To move the zeros $\pm\alpha$ to $\pm\beta$, where $\beta>\alpha$, put
\[
 H(w)=\frac2\alpha\int_0^\infty\sin(2\alpha s)K(w+s)\,ds,\qquad
 K_{\rm new}=K+(\beta^2-\alpha^2)H .
\]
Differentiation and integration by parts give
\[
 \tfrac14 H''+\alpha^2H=K,\qquad
 H'(0)=-4\int_0^\infty\cos(2\alpha s)K(s)\,ds=-2\widehat K(\alpha)=0 .
\]
Uniqueness for the initial value problem makes $H$ even. The integral shows rapid decay on the right and hence also on the left. Fourier transformation yields
\begin{equation}\label{move}
 \widehat K_{\rm new}(z)=\frac{\beta^2-z^2}{\alpha^2-z^2}\,\widehat K(z).
\end{equation}
Thus each move lowers the multiplicity at $\pm\alpha$ by one and raises it at $\pm\beta$ by one, leaving all other zeros unchanged.

\paragraph{Controlling the change in the potential.}
On a narrow strip $|\im w|<h$ where $F$ has no zeros, the asymptotic formula in Section~\ref{ends} gives
$|F(w+s)/F(w)|\le C\exp(9s-c e^{4x}(e^{4s}-1))$
for $x=\re w$ large and $s\geq0$, with $c>0$. Substitution of $y=e^{4x}(e^{4s}-1)$ and a compact interval estimate give
\[
 \int_0^\infty |F(w+s)|\,ds\le C e^{-4x}|F(w)|\qquad (x\geq0).
\]
Write $\|\cdot\|_h$ for the supremum norm on the strip. Put $b_{\rm new}=K_{\rm new}/F$. For $\alpha<\beta\le2\alpha$, the bound $|\sin(2\alpha s)|\le1$ and evenness of $H/F$ yield
\begin{equation}\label{cost}
 |b_{\rm new}(w)-b(w)|=(\beta^2-\alpha^2)\left|\frac{H(w)}{F(w)}\right|
 \le C(\beta-\alpha)e^{-4|\re w|}\|b\|_h .
\end{equation}

\paragraph{Creating all the blocks at once.}
Choose $\delta_m>0$ with $\eta=\sum_{m\ge2}m\delta_m$ as small as desired. By the observation of Heath-Brown and Selberg on Levinson's method, a positive proportion of zeros are simple and on the critical line (see Conrey \cite[p.~1]{Co} and Bui, Conrey and Young \cite[Theorem~1.1]{BCY}). Thus by the Riemann--von Mangoldt formula there are $\gg T\log T$ simple zeros of $\Xi$ in $(0,T)$. For each $m$, arbitrarily high intervals of length $\delta_m$ must contain at least $m$ such zeros, for otherwise subdivision would bound their number by $O_m(T)$.

Choose such intervals $I_m$ disjoint, above $R$ and tending to infinity. In each select $m$ simple zeros and move the first $m-1$ to the last, $\beta_m$, by \eqref{move}. Take $I_m$ high enough that $\beta_m\leq2\alpha$ at every move. Both the total distance moved on the positive axis and the total length of the intervals $\pm I_m$ are at most $\eta<\varepsilon$.

By \eqref{cost} the successive norms $\|b\|_h$ are bounded by $\prod(1+C(\beta-\alpha))\le e^{C\eta}$. Summing the increments, we obtain uniform convergence to an even factor $b_\infty$ with
\[
 |b_\infty(w)-1|\le C\eta e^{C\eta}e^{-4|\re w|}.
\]
For small $\eta$ the factor $b_\infty$ is positive on $\R$ and bounded away from zero on the strip. The potential corresponding to $F b_\infty$ is $q+r$ with $r=-b_\infty'/(2b_\infty)$. Cauchy's estimate yields the required bound for $r$ with $a=h/2$.

By dominated convergence the transforms converge locally uniformly to $\widehat{F b_\infty}$, which is positive at zero. On each bounded disk the zeros and their orders eventually stabilize by \eqref{move}. Rouch\'e's theorem on small circles shows that the limit has exactly those zeros with those orders.

Since $r$ is bounded the domains are unchanged. Replacing $F$ by $F b_\infty$ multiplies the kernels of $U_z$ and $V_z$ by bounded factors. The resolvent and chain arguments of Sections~\ref{ends} and~\ref{scalar} therefore give one block per zero, of size equal to its order.

\paragraph{Why the transition stays at zero.}
The eigenvalues of $\D(t)-irI$ are the zeros of
\[
 G_t(z)=\int_\R F(x)b_\infty(x)e^{tx^2+2izx}\,dx .
\]
Since the kernel is real and even with double exponential decay, de Bruijn's theorem \cite[Theorem~13]{dB} preserves reality of all zeros forward in time. Under RH all zeros of $G_0$ are real by construction.

We adapt the local splitting argument of D.~H.~J. Polymath \cite[Proposition~3.1(ii)]{P} to the double zero $\beta_2$ of $G_0$. Since $\partial_t G_t=-G_t''/4$, putting $t=-s^2$ gives
\[
 s^{-2}G_{-s^2}(\beta_2+su)=\tfrac12G_0''(\beta_2)(u^2+1/2)+O(s).
\]
The left side extends analytically to $s=0$, where it has simple zeros $u=\pm i/\sqrt2$. By the implicit function theorem these zeros produce a conjugate pair $\beta_2\pm is/\sqrt2+O(s^2)$ for small $s>0$. By de Bruijn's theorem the spectrum cannot be entirely real at any negative time.
\end{proof}

\section{From Riemann to Dedekind zeta functions}\label{numberfields}

What changes when ideals take the place of positive integers? We first treat four imaginary quadratic fields with constant coupling. Varying the coupling will allow us to treat every number field. The coupling function will also serve as the weight in the integral condition for the scalar operator. Let $a_m$ count the nonzero integral ideals of norm $m$ in the number field $K$. Then $\zeta_K(s)=\sum_{m\geq1}a_m m^{-s}$ for $\re s>1$. For $K=\mathbb Q$ each $a_m=1$. Write $\Xi_K(z)=\xi_K(\tfrac12+iz)$ for the completed function with poles removed and $F_K$ for its kernel as in \eqref{Fourier}. The normalization of $\xi_K$ up to a positive constant is immaterial.

\subsection*{Keeping the coupling constant}
\begin{prop}[Constant coupling for four imaginary quadratic fields]\label{fourfields}
If $K$ is imaginary quadratic with absolute discriminant $\Delta=3,4,7$ or $8$, then the operator in \eqref{Dirac} with $q=-F_K'/(2F_K)$ and coupling equal to $1$ has all the properties in Theorem~\ref{main} with $\Xi_K$ in place of $\Xi$.
\end{prop}

\begin{proof}
Put $\kappa=2\pi/\sqrt\Delta$. The gamma duplication formula applied to \cite[(2.1)]{HSW} permits the normalization
\[
 \xi_K(s)=s(s-1)\kappa^{-s}\Gamma(s)\zeta_K(s).
\]
Termwise inversion, justified after \eqref{FK} below, gives
\[
 F_K(x)=2e^x\sum_{m\geq1}a_m y_m(y_m-2)e^{-y_m},\qquad y_m=\kappa m e^{2x}.
\]
Changing variables from $x$ to $y_m$ checks each transform. Since $\kappa>2$, $F_K$ is positive on $[0,\infty)$ and hence everywhere by evenness. On smaller closed strips in $|\im x|<\pi/4$ the first term dominates at the right end. As in Section~\ref{ends}, $q$ is analytic in a strip with differentiable asymptotics $q(x)=\kappa e^{2x}-5/2+O(e^{-2x})$. Section~\ref{complete} applies with $\|h_z\|_2^2=\Xi_K(iy)$, using $a=\sigma$, $b=\tau$ in the gamma product and $\zeta_K$ in the Euler product.
\end{proof}

\subsection*{Allowing the coupling to vary}
Why allow the coupling to vary? For $K=\mathbb Q(\sqrt{-43})$ the kernel $F_K$ changes sign, as we now show. The polynomial $X^2-X+11$ of $(1+\sqrt{-43})/2$ is irreducible modulo $2,3,5$ and $7$. Thus these primes are inert and the only nonzero $a_m$ for $m<11$ are $a_1=a_4=a_9=1$.

Choose $x$ so that $\kappa e^{2x}=1$, where $\kappa=2\pi/\sqrt{43}$. Then $y_m=m$ in the formula for $F_K$ in the proof of Proposition~\ref{fourfields}. Since a quadratic field has at most $j+1$ ideals of norm $p^j$ for each prime $p$, unique factorization of ideals bounds $a_m$ by the number of divisors of $m$ and hence by $m$. Consequently,
\[
 \frac{F_K(x)}{2e^x}
 \leq -e^{-1}+8e^{-4}+63e^{-9}+\sum_{m\geq11}m^3e^{-m}
 \leq -e^{-1}+8e^{-4}+63e^{-9}+2\cdot11^3e^{-11}<0,
\]
since the ratio of successive terms in the tail is at most $(12/11)^3/e<1/2$. Yet $F_K(x)>0$ whenever $\kappa e^{2x}>2$. At a zero of $F_K$ the prescription $q=-F_K'/(2F_K)$ would make the potential singular.

For a general field write $F_K=b e^{-2Q}$ with $Q$ real and even and $b$ bounded. With $b$ in the lower left entry of \eqref{Dirac}, the second equation becomes $(h_zv)'=ib h_z^2$. In \eqref{inverse} replace $g-U_zf$ by $g-bU_zf$, $g-u$ by $g-bu$ and the denominator by $[h_z,bh_z]=\Xi_K(z)$. Thus we can dispense with positivity of $F_K$ if we choose $Q$ to retain the completeness estimate.

Let $n$ be the degree of $K$, $\Delta$ its absolute discriminant and $r_2$ the number of pairs of complex embeddings. Take $n-r_2$ of the $\epsilon_j$ equal to zero and the others equal to one. With $c=\pi\Delta^{-1/n}$ we use \cite[Section 2.1]{HSW} in the normalization
\[
 \xi_K(s)=\tfrac12s(s-1)c^{-ns/2}\zeta_K(s)
 \prod_{j=1}^n\Gamma\big((s+\epsilon_j)/2\big).
\]
For imaginary quadratic fields this choice multiplies the completion used in Proposition~\ref{fourfields} by $\sqrt\pi$.

\begin{theorem}[A Dirac system for every number field]\label{ded}
Put $\alpha=4/n$, $d=(5+r_2-n)/2$ and $\beta=1+\alpha d$. Choose
\[
 Q_K(x)=nc\cosh(\alpha x)-\frac{\beta}{2\alpha}\log(2\cosh(\alpha x)),\qquad
 q_K=Q_K',\qquad b_K=e^{2Q_K}F_K .
\]
If $q_K$ and $b_K$ replace $q$ and the constant coupling $1$ in \eqref{Dirac}, then all conclusions of Theorem~\ref{main} hold with $\Xi_K$ in place of $\Xi$. Under the extended Riemann hypothesis \cite[Theorem 1.1]{O} the spectrum is real.
\end{theorem}

\begin{proof}
For $\sigma>1$ use the inverse transform
\begin{equation}\label{FK}
 F_K(x)=\frac{e^x}{\pi i}\int_{\re s=\sigma}\xi_K(s)e^{-2sx}\,ds .
\end{equation}
On this line Stirling's formula and absolute convergence of the ideal sum permit termwise inversion. To shift the contour, fix $0<\delta<n\pi/4$ and apply the maximum principle on $1-\sigma\leq\re s\leq\sigma$ to $\xi_K(s)\exp(\pm i\delta s+\varepsilon s^2)$. Stirling's formula and the functional equation bound both vertical sides uniformly for $0<\varepsilon\leq1$. On the horizontal sides the product tends to zero for fixed $\varepsilon$ since $\xi_K$ has order one \cite[Section~2.1]{HSW}. Letting $\varepsilon\downarrow0$, we obtain $|\xi_K(s)|\leq C_{\sigma,\delta}e^{-\delta|\im s|}$ throughout the strip.

By choosing $\delta>2|\im x|$ we see that the integral is holomorphic in $|\im x|<n\pi/8$. Shifting to $\re s=\tfrac12$ recovers the Fourier representation. Evenness follows from the functional equation and reality from conjugation.

For the tail it suffices to compare the product with a single gamma factor. Set
\[
 D(s)=ns/2+d,\qquad M(s)=\frac{\Gamma(D(s))}{(nc)^{D(s)}}.
\]
Stirling's formula, uniform in the right half-plane, and $\zeta_K(s)=1+O(2^{-\sigma})$ give
$\xi_K(s)=C_K M(s)(1+O(1/\sigma))$ on $\re s=\sigma\to\infty$, with $C_K>0$. The powers of $s$ agree since $d-1/2=2+(r_2-n)/2$. Substituting $D(s)$ in \eqref{FK}, we find that the inverse of $M$ is exactly $\alpha e^{\beta x-nc e^{\alpha x}}$.

To estimate the error, choose $a=D(\sigma)=nc e^{\alpha x}$ as $x\to\infty$. Retaining the first $\lfloor a\rfloor$ terms of the gamma product in Section~\ref{complete}, we obtain for $a\geq2$
\[
 \frac{|\Gamma(a+iu)|}{\Gamma(a)}
 \leq \left(1+\frac{u^2}{4a^2}\right)^{\!-\lfloor a\rfloor/2}
 \leq (1+u^2/(16a))^{-1}.
\]
Thus $\int_\R|M(\sigma+it)|\,dt\leq C\sqrt a\,M(\sigma)$. Since
$e^{x-2\sigma x}\sqrt a\,M(\sigma)\asymp e^{\beta x-a}$ by Stirling, we obtain
\[
 F_K(x)=C_K\alpha e^{\beta x-a}\big(1+O(1/a)\big).
\]
Since $2Q_K(x)=a-\beta x+O(1/a)$ at the right end, $b_K$ tends to $C_K\alpha>0$ at both ends. It is real, even and bounded. The logarithm in $Q_K$ is analytic in $|\im x|<n\pi/8$, and $q_K(x)=4c\sinh(\alpha x)-(\beta/2)\tanh(\alpha x)$ has the exponential tails required in Section~\ref{ends}.

Put $h_z(x)=e^{-Q_K(x)+izx}$. For $\Xi_K(z)\ne0$ the analogue of \eqref{res} for the resolvent $R_K(z)$ is
\[
 \frac{\|h_{iy}\|_2^2}{|\Xi_K(z)|}
 \leq\|R_K(z)\|\leq C\left(1+\frac{\|h_{iy}\|_2^2}{|\Xi_K(z)|}\right).
\]
The lower bound is the norm of the upper right block $h_z[h_z,\cdot]/\Xi_K(z)$. The upper bound follows as in Section~\ref{ends} from the modified formula \eqref{inverse}, since multiplication by $b_K$ is bounded on $L^2(\R;\C)$.

How does $\|h_{iy}\|_2^2$ compare with $\Xi_K(iy)$? $\Xi_K(iy)/\|h_{iy}\|_2^2$ is the average of $b_K$ against the probability density $h_{iy}^2/\|h_{iy}\|_2^2$. As $|y|\to\infty$, the mass of each compact interval tends to zero by comparison with a fixed interval farther out in the direction of $-y$. Hence the average tends to $C_K\alpha>0$, giving
\[
 \frac{1}{\|b_K\|_\infty}\leq\frac{\|h_{iy}\|_2^2}{|\Xi_K(iy)|}\leq C
 \qquad (|y|\ \text{large}).
\]
Thus $\|R_K(iy)\|$ stays bounded away from zero for large $|y|$, excluding bounded similarity to a normal operator.

In Lemma~\ref{growth} replace $\Xi(z)$ by $\Xi_K(z)$ and $\Xi(iy)$ by $\|h_{iy}\|_2^2$, as we now justify. For large $|y|$ we just proved $\|h_{iy}\|_2^2\leq C|\Xi_K(iy)|$. Since $\Xi_K$ has order one, the hypothesis on $\Xi_K p$ and Levin's quotient theorem again imply that $p$ has order at most one. Apply the gamma estimate to each factor and use $\zeta_K(\sigma)/|\zeta_K(\sigma+i\tau)|\leq\zeta_K(2)^2$ for $\sigma=\tfrac12+|y|\geq2$. The sector argument is unchanged.

Since $|\Xi_K(z)|\leq\|b_K\|_\infty\|h_{iy}\|_2^2$, the resolvent bound verifies the hypothesis with $\nu=0$ for $p(z)=\langle R_K(z)f,G\rangle$ as in Section~\ref{complete}. The function $p$ is therefore constant. Since $\Xi_K$ might vanish at zero, we differentiate at $2i$, which lies outside the strip $|\im z|<\tfrac12$ containing the zeros. Thus $0=p'(2i)=\langle R_K(2i)^2 f,G\rangle$ for all $f$, and hence $G=0$ by density of the range.
\end{proof}

Conjugation by $\operatorname{diag}(e^{-Q_K},e^{Q_K})$ as in Section~\ref{conjugation} changes the coupling to $b_K e^{-2Q_K}=F_K$. The weights $e^{-2Q_K}$ and $e^{2Q_K}$ remain positive even if $F_K$ changes sign. The lower left entry of the transfer matrix \eqref{transfer} becomes $i\Xi_K(z)$.

\begin{cor}[One integral condition for every number field]\label{dedscalar}
If $K$ is any number field, then Theorem~\ref{scalarthm} holds with $\Xi_K$ in place of $\Xi$ for
\[
 T_K w=-\tfrac i2 w'-iq_Kw,\qquad
 \operatorname{dom}T_K=\left\{w\in H^1(\R;\C):q_K w\in L^2(\R;\C),\ \int_\R b_K(x)w(x)\,dx=0\right\}.
\]
The chain formula uses $e^{-2Q_K}$ in place of $F$, and the Dirac operator in the assertion about bounded similarity is the one in Theorem~\ref{ded}.
\end{cor}

\begin{proof}
Put $\ell_K(w)=\int_\R b_K w\,dx$. Since $b_K$ is bounded, $\ell_K$ is continuous in the graph norm. For density take $\varphi\in C_c^\infty(\R;\C)$ of integral one and put $\varphi_R(x)=R^{-1}\varphi(x/R)$. By dominated convergence,
\[
 \ell_K(\varphi_R)=\int_\R b_K(Rx)\varphi(x)\,dx\longrightarrow C_K\alpha>0 .
\]
Thus for $f\in C_c^\infty(\R;\C)$ and $R$ large, $f-\ell_K(f)\varphi_R/\ell_K(\varphi_R)$ belongs to $\operatorname{dom}T_K$ and tends to $f$ in $L^2(\R;\C)$ since $\|\varphi_R\|_2=R^{-1/2}\|\varphi\|_2$. The resolvent and Jordan chain arguments apply unchanged since $\ell_K(h_z^2)=\Xi_K(z)$.

For completeness suppose $G\in L^2(\R;\C)$ is orthogonal to all the Jordan chains of $T_K$. As in Section~\ref{scalar}, the quotient
\[
 p(z)=\frac{\langle h_z^2,G\rangle}{\Xi_K(z)}
\]
extends to an entire function since the numerator vanishes to at least the order of each zero of the denominator. The estimate $\|h_z^2\|_2\leq C(1+|y|)^{1/2}\|h_{iy}\|_2^2$ and Lemma~\ref{growth} as adapted above with $\nu=1/2$ imply that $p$ is constant, say $a$. Thus $e^{-2Q_K}(\overline G-a b_K)$ has vanishing Fourier transform, and so $\overline G=a b_K$ almost everywhere. Hence $G=0$ since $b_K\notin L^2(\R;\C)$.

For instability choose $\ell_K(\varphi)=1$ and use Stirling's formula for $\Xi_K(r+i)$. The resolvent comparison also carries over since multiplication by $b_K$ preserves relative compactness in $L^1(\R;\C)$ and the Dirac lower bound has numerator $\|h_i\|_2^2>0$.
\end{proof}

\subsection*{How arithmetic forces Jordan chains}

How can simple zeros of an $L$-function give rise to nontrivial Jordan chains? Suppose $K/\mathbb Q$ is Galois with group $S_3$, the permutation group on three letters. Artin factorization gives
\[
 \zeta_K(s)=\zeta(s)\,L_1(s)\,L_2(s)^2.
\]
Here $L_1$ and $L_2$ are the Artin $L$-functions of the sign and standard representations of $S_3$, respectively. The exponent $2$ is the dimension of the standard representation.

Browkin \cite[Theorem~5.2]{Br} used Weinstein's theorem that $L_2$ has infinitely many zeros on the critical line. Each is a multiple zero of $\zeta_K$. Thus the operators in Theorem~\ref{ded} and Corollary~\ref{dedscalar} have nontrivial Jordan chains at infinitely many \emph{real} eigenvalues. If $L_2$ vanishes simply at $\tfrac12+i\gamma$ and the other factors do not vanish there, then each operator has a single Jordan block of size two at $\gamma$.

Answering Browkin's question, Hu, Kaneko, Martin and Schildkraut \cite[Theorems~1.1 and~1.2]{HKMS} deduced from Stark's theorem that if $K$ is Galois over a subfield $k$ with nonabelian group $G$, then $\zeta_K$ has infinitely many multiple zeros in the critical strip. They also proved that if $G$ has an irreducible complex representation of dimension at least three, then infinitely many zeros have order at least three. The extended Riemann hypothesis places all these zeros on the critical line.

Browkin \cite[Theorem~5.1]{Br} found zeros of arbitrarily high order as $K$ varies. Thus even within this arithmetic family the lengths of Jordan chains are unbounded. A proof of simplicity for the Riemann zeros must use some feature distinguishing $\mathbb Q$ from these examples.

\section{Hedenmalm's equation, spectral asymptotics and the primes}\label{count}

We return to the Riemann zeta function. We first square the Dirac operator and then relate its scalar reduction to Hedenmalm's equation. The zero count suggests exponential confinement. We compare the eigenvalues of the Dirac operator with its singular values, then ask how much of the count an ordinary Schr\"odinger potential can reproduce. We end by testing selfadjoint Dirac models that incorporate finitely many prime powers.

\paragraph{Keeping one copy of each square.}
For $Y=(u,v)$ put $(JY)(x)=(u(-x),-v(-x))$. Since $q$ is odd, $J\D=-\D J$. Thus $\D^2$ preserves $\mathcal H_+=\ker(J-I)$, where $u$ is even and $v$ odd. Let $L_+$ be its restriction to $\mathcal H_+$ with domain $\mathcal H_+\cap\operatorname{dom}\D^2$. Its inverse is the restriction of the compact operator $\D^{-2}$.

The involution $J$ exchanges the root spaces at $z$ and $-z$. The map $Y\mapsto Y+JY$ identifies either space with the part of their sum in $\mathcal H_+$. Since $z\ne0$, squaring preserves the block length. Spectral mapping for the compact inverse gives
\[
 \sigma(L_+)=\{-(\rho-\tfrac12)^2:\xi(\rho)=0\},
\]
counting the order at either member of each pair once. Under RH these squares are positive. Applying $(I+J)/2$ to the root vectors, we obtain a complete family for $L_+$. The diagonal entries of $L_+$ are $-(\partial_x+q)^2$ and $-(\partial_x-q)^2$, with lower left entry $-2iq$.

Alternatively, eliminate $u$ from the original system by substituting $u=(z-B)v$ into $(A-z)u=0$. Then
\begin{equation}\label{pencil}
 -v''+(q^2+q'-2izq)v=z^2v,\qquad v\in\V,\quad (z-B)v\in\V .
\end{equation}
Thus the scalar reduction is a quadratic pencil with a term linear in $z$.

\paragraph{The exact relation to Hedenmalm's equation.}
How does \eqref{pencil} become Hedenmalm’s linear pencil? His equation \cite[Section~3.2, Theorem~3.3.3]{H} on $t>0$ is $\mathbf L_{\phi_{00}}(\mathbf D^\times+z)u_z^{\mathrm H}=0$, where we use the superscript $\mathrm H$ for Hedenmalm and
\ifdefined\pdfinterwordspaceoff\pdfinterwordspaceoff\fi
\[
 \mathbf D^\times=-it\partial_t,\qquad
 \mathbf L_\phi f=\mathbf D^\times f+f\mathbf D^\times\phi,\qquad
 \phi_{00}(t)=-\log\Theta_{00}(it^2).
\]
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
Put $t=e^{2x}$. Then $\mathbf D^\times=-\tfrac i2\partial_x$ and $\Theta_{00}(it^2)=F(x)/4$ by \cite[(1.2.3)]{H} and \eqref{kernel}. Thus $\mathbf D^\times\phi_{00}=-iq$ and $\mathbf L_{\phi_{00}}=\widetilde T$ as differential expressions.

Now define $(\mathcal M_zv)(t)=h_{-z}(x)v(x)$. Differentiating directly, we find
\[
 2(\mathbf D^\times+z)\mathcal M_z=\mathcal M_z(z-B),\qquad
 2\mathbf L_{\phi_{00}}\mathcal M_z=\mathcal M_z(A-z).
\]
Thus $(A-z)(z-B)v=0$ implies $\mathbf L_{\phi_{00}}(\mathbf D^\times+z)\mathcal M_zv=0$. The factor $e^{-izx}$ in $\mathcal M_z$ lowers the degree in $z$ from two to one.

Wrede and Casu \cite[Sections 2--3]{WC} write Hedenmalm's equation as a first order system and match the integral solutions from the two ends. In their system the spectral parameter enters only the second equation, whereas in \eqref{Dirac} it multiplies both components.

\paragraph{Two primitives of the scalar eigenfunction.}
How does Hedenmalm's second order equation reduce to our first order equation?
Set $W_z(x)=2t^{iz}u_z^{\mathrm H}(t)$. Differentiating $u_z^{\mathrm H}(t)=\tfrac12 t^{-iz}W_z(x)$ yields
\[
 \mathbf L_{\phi_{00}}(\mathbf D^\times+z)u_z^{\mathrm H}
 =-\tfrac i4 t^{-iz}(\widetilde T-z)W_z',
\]
and so $W_z'$ satisfies our scalar equation $(\widetilde T-z)W_z'=0$. Why the factor $2$ in $W_z$? With Hedenmalm's normalization \cite[Theorem~3.3.3]{H} we have
\[
 W_z(x)=2\int_0^t s^{iz}\Theta_{00}(is^2)\,\frac{ds}{s}.
\]
Since $dt/t=2\,dx$, we obtain $W_z'(x)=4t^{iz}\Theta_{00}(it^2)=F(x)e^{2izx}=w_z(x)$.

Now let us examine the two boundary conditions in Table~\ref{comparison}. Decay at $t=0$ fixes the constant of integration by requiring $W_z(-\infty)=0$. Thus $W_z(x)=\int_{-\infty}^x w_z(s)\,ds$. Decay at $t=\infty$ now requires
\[
 0=W_z(+\infty)=\ell(w_z)=\Xi(z).
\]
Conversely, if $\ell(w_z)=0$, then $W_z(x)=-\int_x^\infty w_z(s)\,ds$. Since $w_z$ decays faster than every exponential and $|t^{iz}|=t^{-\im z}$, the two integral representations yield the required decay of $u_z^{\mathrm H}$ at both ends. Thus taking $w=W_z'$ converts Hedenmalm's generalized eigenvalue problem into the ordinary eigenvalue problem $Tw=zw$, with his two boundary conditions accounting precisely for the single integral condition in the domain of $T$. Although the transformation from \(u_z^{\mathrm H}\) to \(w\) depends explicitly on the spectral parameter \(z\), the resulting operator \(T\) and its domain are independent of \(z\).

Finally, where does Hedenmalm's solution appear in our Dirac system? At a zero of $\Xi$, normalizing by $u=h_z$, we find from \eqref{primitive} that
\[
 W_z'=u^2,\qquad W_z=-iuv.
\]
In particular, \((\mathcal M_zv)(t)=h_{-z}(x)v(x)=2i u_z^{\mathrm H}(t)\). Here again the transformation from \(u_z^{\mathrm H}\) to \(v\) depends explicitly on the spectral parameter \(z\), although the Dirac operator \(\D\) and its domain are independent of \(z\).

An earlier spectral interpretation uses the dilation generator on a quotient of a Fr\'echet space. Meyer \cite[Section 4, Corollary 4.2]{Me} obtained the nontrivial zeta zeros with multiplicities as eigenvalues of the transposed operator. In the quotient itself, Li \cite[p.~2]{Li} recalls his 2019 formula for $F_\rho$. We now identify the other primitive in that formula. For a nontrivial zero $\rho=\tfrac12+iz$ put $\eta(t)=8\pi t^2(\pi t^2-3/2)e^{-\pi t^2}$. By \eqref{kernel}, $t^\rho\sum_{m\geq1}\eta(mt)=w_z(x)$, and so
\[
 t^\rho F_\rho(t)=\int_t^\infty r^\rho\sum_{m\geq1}\eta(mr)\,\frac{dr}{r}
 =2\int_x^\infty w_z(s)\,ds .
\]
Since $\ell(w_z)=0$, the two integrals of $w_z$ sum to zero and hence $t^{1/2}F_\rho(t)=-4u_z^{\mathrm H}(t)$.

Subsequent to the \href{https://hexagonmath.org/2612.01600v1}{first Hexagon version} of this paper, Le Blanc \cite[Proposition~13.3]{LB} showed that his centered generator of translations has the same spectrum and Jordan block sizes as $i\D$. He too proved compactness of the resolvent and completeness of the generalized eigenfunctions.

Where does Riemann's kernel enter each construction? Le Blanc factors out the closed linear span of all translates of $k_0$ in a weighted $L^2$ space, where $2k_0(2x)=F(x)$ \cite[(9.5), Theorem~9.2]{LB}. In our Dirac system the kernel enters directly through the potential $q=-F'/(2F)$. We thus obtain a local first order differential operator on the usual $L^2$ space, with explicit eigenfunctions.

Le Blanc's generator and $i\D$ cannot be boundedly similar, since the resolvent of his generator tends to zero in norm along the positive real axis by the Laplace integral \cite[proof of Proposition~13.3]{LB}, whereas \eqref{res} shows that the resolvent of $i\D$ does not.

\paragraph{Two counts.}
Recall that $N_+(T)$ counts the eigenvalues of $\D$ in $(0,T]$ with algebraic multiplicity. Under RH, Theorem~\ref{main} and \cite[Theorem 1.1]{HSW} give
\begin{equation}\label{countformula}
 N_+(T)=W_0(T)+O(\log T),\qquad W_0(T)=\frac{T}{2\pi}\left(\log\frac{T}{2\pi}-1\right).
\end{equation}
Take $T=\sqrt E$ to count the eigenvalues of $L_+$ through energy $E$. A regular Dirac system on a finite interval with bounded coefficients and fixed linear endpoint conditions cannot reproduce \eqref{countformula}, since iteration of the integral equation bounds its transfer matrix by $Ce^{C|z|}$ and by Jensen's formula a nonzero characteristic determinant has only $O(T)$ zeros.

We count the singular values $s_j(\D)$, the eigenvalues of $(\D^*\D)^{1/2}$ with multiplicity, independently of the zeta zeros. We first derive the following scaled form of Rahm's estimate \cite[Theorem 1.2]{R}. For a real potential on $[0,\infty)$ of the form
$V(x)=C^2e^{2\alpha x}+O(e^{\alpha x})$, $C,\alpha>0$, with bounded error on compact sets, the count through $T^2$ for a fixed separated selfadjoint boundary condition is
\begin{equation}\label{Morse}
 \frac{T}{\pi\alpha}\left(\log\frac{2T}{C}-1\right)+O(1).
\end{equation}
To prove \eqref{Morse}, bracket the error by $\pm K e^{\alpha x}$ and set $u=\alpha x+\log(2C/\alpha)$. After division by $\alpha^2$ the comparison potentials are $\tfrac14e^{2u}\pm K e^u/(2C\alpha)$. The estimate of Lagarias \cite[Theorem 3.2]{L} at energy $(T/\alpha)^2$ and the min--max principle give the result.

For the uncoupled system, the integration by parts identity in Section~\ref{ends} gives the closed quadratic forms of $A^*A$ and $B^*B$ on $\V$, with potentials $q^2-q'$ and $q^2+q'$, respectively. Since both potentials are even, the even and odd functions yield Neumann and Dirichlet problems on the half-line, respectively. By \eqref{tails} all four problems satisfy \eqref{Morse} with $C=2\pi$ and $\alpha=4$. The min--max principle bounds the shift of each singular value under the coupling by one. Hence
\begin{equation}\label{singcount}
 \#\{j:s_j(\D)\leq T\}=\frac{T}{\pi}\left(\log\frac{T}{\pi}-1\right)+O(\log T).
\end{equation}
The $T\log T$ term agrees with that of $2N_+(T)$ in \eqref{countformula}. The linear terms differ by $(\log2)T/\pi$. Treating $\D$ as normal would miss this discrepancy.

For Theorem~\ref{ded} use $C=2c$ and $\alpha=4/n$ instead. The bounded coupling again changes the count by at most $O_K(\log T)$, giving
\[
 \frac{T}{\pi}\log\!\left(\Delta\left(\frac{T}{\pi e}\right)^{\!n}\right)+O_K(\log T).
\]
The number of eigenvalues with $|\re z|\leq T$ has $2\pi e$ in place of $\pi e$ by \cite{HSW}. Thus both the degree and discriminant enter the differential coefficients at the scale predicted by the zero count.

\paragraph{The prime weights in the resolvent trace.}
Section 3 of \cite{O} uses a smoothed explicit formula to turn a hypothetical zero off the line into a persistent excess in a weighted prime count. In the rational case the coefficient at $p^\nu$ in (3.8) there is $(\log p)/p^\nu$. We now recover these weights from the resolvent trace.

We express the paired product of Voros \cite[(54)--(55)]{V} and its logarithmic derivative in terms of $L_+$.

By \eqref{singcount}, $\D^{-1}$ is Hilbert--Schmidt, and so $\mathcal K=L_+^{-1}$ is trace class. Since $\Xi$ is even of order one, $w\mapsto\Xi(\sqrt w)$ is entire of order $1/2$. Its genus zero product and the multiplicity formula for $L_+$ give
\begin{equation}\label{det}
 \det(I-w\mathcal K)=\frac{\Xi(\sqrt w)}{\Xi(0)}.
\end{equation}
Set $w=-y^2$ in \eqref{det} and take the logarithmic derivative with respect to $y$. By the functional equation, for $s=\tfrac12+y>1$ and $\psi=\Gamma'/\Gamma$ we have
\begin{align*}
 2y\,\tr (L_++y^2)^{-1}
 &=\frac{\xi'}{\xi}(s)\\
 &=\frac1s+\frac1{s-1}-\frac12\log\pi+\frac12\psi(s/2)
 -\sum_p\sum_{\nu\geq1}\frac{\log p}{p^\nu}\,e^{-(s-1)\nu\log p}.
\end{align*}
The first four terms come from the polynomial, exponential and gamma factors. The last sum is a Laplace transform in $s-1$ of the prime power measure in \cite[(3.8)]{O}.

\subsection*{Why even a flexible scalar potential can fail}

Wu and Sprung \cite[(3)--(7)]{WS} inverted a phase integral for the smooth zero count, taking the zero heights as energies. Here the energies are the squared heights. Matching the two main terms in \eqref{countformula} by \eqref{Morse} forces $\alpha=2$ and $C=4\pi$, but the Morse count misses the fluctuations, as Lagarias \cite[pp.~347--348]{L} emphasized. Can a more flexible phase integral reproduce them? We give two proofs that it cannot. The first uses the size of the fluctuations and the second shows how the primes produce them.

\begin{theorem}[A lower bound on the error of a phase integral]\label{phase}
Assume RH. For a real measurable potential $V$ on an interval $I$, put
\begin{equation}\label{bounded}
 M(t)=\frac1\pi\int_I \sqrt{(t^2-V(x))_+}\,dx,\qquad E(t)=N_+(t)-M(t).
\end{equation}
If the integral is infinite, take $|E(t)|=\infty$. Then
\begin{equation}\label{variance}
 \frac1R\int_R^{2R}|E(t)|^2\,dt\ \geq\ \frac{1}{2\pi^2}\log\log R-O(1)\qquad(R\to\infty).
\end{equation}
In particular the error cannot be bounded.
\end{theorem}

\paragraph{An estimate for both proofs.}
Suppose $\int_R^{2R}|E(t)|^2\,dt\leq R\log R$, since otherwise \eqref{variance} holds. Put $h=\sqrt R$. By averaging choose $a\in[R,R+h]$, $b\in[2R-3h,2R-2h]$ and $t_0\in[2R-h,2R]$ away from zero ordinates with $|E(t)|\leq R^{1/4}\sqrt{\log R}$ at all three points. By \eqref{countformula}, $M(t_0)=O(R\log R)$. Where $V(x)\leq(2R-2h)^2$, the integrand in $M(t_0)$ is at least a constant times $R^{3/4}$. Hence
\[
 |\{x:V(x)\leq(2R-2h)^2\}|=O(R^{1/4}\log R).
\]
Suppose $f$ and a primitive of $f$ are bounded in modulus by $L$ on $[a,b]$. We claim that
\begin{equation}\label{common}
 \left|\int_a^b f(t)\,dM(t)\right|\leq C L R^{3/4}\log R .
\end{equation}
Applying Tonelli's theorem to the nonnegative derivatives of the phase integrands shows that $M$ is absolutely continuous on $[a,b]$. Since $f$ is bounded, Fubini permits integration first in $t$. Only the set just estimated contributes. For $V(x)=v^2\geq0$ with $v\geq0$, the derivative vanishes below $v$ and equals $t/\sqrt{t^2-v^2}$ above it. Its integral on $[v,v+1]$ is $\sqrt{2v+1}$. Beyond that interval it decreases from $O(\sqrt R)$, and so integration by parts against the primitive costs $O(L\sqrt R)$. For $V(x)<0$ the derivative increases and is at most one, giving $O(L)$ instead. Integration in $x$ proves \eqref{common}.

\begin{proof}[\textbf{Proof by the second moment}]
Write $S(t)=\pi^{-1}\arg\zeta(\tfrac12+it)$ with the argument continued from $2$ via $2+it$. Away from zero ordinates the Riemann--von Mangoldt formula gives
\[
 N_+(t)=M_0(t)+S(t)+O(1/t),\qquad M_0(t)=W_0(t)+\tfrac78 .
\]
Let $S_1,S_2$ be successive primitives of $S$ normalized as in Chirre and Quesada-Herrera \cite[Section~1.1]{CQ}. We use Littlewood's bounds $S,S_1,S_2=O(\log t)$ under RH and Selberg's second moment estimate \cite[(1.2) and discussion of (1.4)]{CQ},
\[
 \int_0^T S(t)^2\,dt=\frac{T}{2\pi^2}\log\log T+O(T).
\]

We estimate the cross term on $[a,b]$ by integration by parts as follows.
\[
 \int_a^b S(t)(M_0(t)-M(t))\,dt
 =\big[S_1(M_0-M)\big]_a^b-\int_a^b S_1(t)\,d(M_0-M)(t)=o(R).
\]
At $a,b$ we have $M_0-M=E-S+O(1/R)$, and so the boundary term is $O(R^{1/4}(\log R)^{3/2})$. The $M$ term is $O(R^{3/4}\log^2 R)$ by \eqref{common} and the $M_0$ term is $O(\log^2 R)$ by one more integration by parts using $S_2$ and the increasing derivative $M_0'$.

Now $E^2\geq S^2+2S(E-S)$ and the $O(1/t)$ remainder contributes $O(\log R)$ after integration. The discarded end intervals cost $O(h\log^2 R)$ in the integral of $S^2$. Hence $\int_R^{2R} E^2\,dt\geq\int_R^{2R} S^2\,dt-o(R)$, proving \eqref{variance}.
\end{proof}

\begin{remark}
The coefficient $1/(2\pi^2)$ in \eqref{variance} is sharp, as one sees by taking $V(x)=16\pi^2e^{4x}$ on $[0,\infty)$. For $t>4\pi$ put $a=4\pi/t$. Substituting $u=ae^{2x}$ in \eqref{bounded} yields
\[
 M(t)=\frac{t}{2\pi}\int_a^1\frac{\sqrt{1-u^2}}{u}\,du
 =\frac{t}{2\pi}\left(\log\frac{1+\sqrt{1-a^2}}{a}-\sqrt{1-a^2}\right)
 =W_0(t)+O(1/t).
\]
Thus under RH the error is $E(t)=S(t)+7/8+O(1/t)$ away from zero ordinates. Since $\int_R^{2R} S(t)\,dt=S_1(2R)-S_1(R)=O(\log R)$, squaring and applying Selberg's second moment estimate from the preceding proof gives
\[
 \frac1R\int_R^{2R}|E(t)|^2\,dt=\frac{1}{2\pi^2}\log\log R+O(1).
\]
\end{remark}

\begin{proof}[\textbf{Alternative proof using primes}]
We show how each prime contributes a sine wave that the phase integral cannot match. For a prime $p\leq X=R^{1/4}$ put $\omega=\log p$. Gonek's uniform version of Landau's formula \cite[Theorem 1 and p.~93]{G} gives
\[
 \int_a^b\cos(\omega t)\,dN_+(t)
 =-\frac{(b-a)\log p}{2\pi\sqrt p}+O(\sqrt p\log^2 R).
\]
Here we subtracted the sums of $p^\rho$ at $b$ and $a$, divided by $\sqrt p$ and took real parts using RH. Apply \eqref{common} with $f(t)=\cos(\omega t)$ and integrate by parts against $dE$. Since $b-a=R+O(h)$ and $\omega\geq\log2$, we obtain
\[
 \frac1R\int_a^b E(t)\sin(t\log p)\,dt
 =-\frac{1}{2\pi\sqrt p}+O(R^{-1/4}\log^2 R).
\]

Set $W(t)=\sum_{p\leq X}\sin(t\log p)/(\pi\sqrt p)$. Since $\sum_{p\leq X}p^{-1/2}=O(\sqrt X)$, the weighted errors sum to $o(1)$. The distinct frequencies differ by at least $1/X$, and so integrating products of sines costs $O(X^2/R)$ in total off the diagonal. Thus
\[
 -\frac1R\int_a^b E W\,dt
 =\frac1{2\pi^2}\sum_{p\leq X}\frac1p+o(1)
 =\frac1R\int_a^b W^2\,dt+o(1).
\]
Expanding $(E+W)^2\geq0$ now proves \eqref{variance}, since taking logarithms in $\prod_{p\leq X}(1-1/p)^{-1}\geq\sum_{m\leq X}1/m$ gives $\sum_{p\leq X}1/p\geq\log\log X-O(1)$.
\end{proof}

\begin{cor}[Exclusion of convex tails]\label{convex}
Assume RH. If a half-line Schr\"odinger operator has a real confining $C^1$ potential that is eventually convex and a fixed separated selfadjoint boundary condition, then its spectrum cannot equal the squared positive zero ordinates with multiplicities. The same conclusion holds on the whole line with two eventually convex tails.
\end{cor}

\begin{proof}
By convexity and confinement the potential is eventually strictly increasing on each outward tail. The Titchmarsh estimate in Lagarias \cite[Theorem 3.1]{L} ensures a bounded remainder relative to \eqref{bounded} for these half-line potentials, contrary to Theorem~\ref{phase}. On the whole line insert a Dirichlet condition at one interior point, changing the count by at most one by interlacing, and apply the same estimate on each side.
\end{proof}

By \eqref{Morse} the proof of Corollary~\ref{convex} also applies to perturbations of $C^2e^{2\alpha x}$ by $O(e^{\alpha x})$, since the count changes by only $O(1)$ even if convexity is lost. Theorem~\ref{phase} leaves open highly oscillatory real potentials without a bounded phase remainder and complex potentials.

\subsection*{Why a fixed prime cutoff misses the zeros}

Can a selfadjoint Dirac operator reproduce the fluctuations if we put the primes into the operator itself? Consider first the exponential mass model
\[
 H_0=-2i\sigma_2\frac{d}{du}+m(u)\sigma_1,\qquad
 m(u)=4\pi e^u,\qquad u>0,\quad \psi_2(0)=0,
\]
where the $\sigma_j$ are the Pauli matrices. This operator occurs already in Burnol \cite[(136)--(143)]{Bu} on taking $a_0=\pi$, translating his variable by $\log\pi$ and multiplying his operator by $-2$. Sierra \cite[(23), (31) and (41)--(44)]{Si} identified the scale giving both principal terms of the zeta count. For $m_{\rm S}\ell_1=2\pi$ and $\vartheta=0$, where $m_{\rm S}$ is Sierra's mass, the unitary change
\[
 \rho=\ell_1 e^u,\qquad \psi(u)=\sqrt{\rho/2}\,(I+i\sigma_1)\chi(\rho)
\]
carries twice his massive Rindler Hamiltonian to $H_0$.

Kr\"uger \cite{K1,K2} adds a multiplication operator $p\sigma_3$ and an integral operator $K$. For fixed $X$, the function $p$ is a linear combination of $e^{-u/L}\cos(u\log n)$ over prime powers $n\leq X$, with $L>0$. The kernel of $K$ uses $\cos((u-v)\log n)$ with exponential decay in each variable. Expanding the cosine of the difference shows that $K$ has finite rank, as Kr\"uger observes \cite[Proposition 5.1]{K2}. The next corollary sharpens Kr\"uger's $o(T)$ remainder \cite[Corollary 6.2]{K2} to $O(1)$ for each fixed cutoff.

\begin{cor}[Exclusion of fixed prime cutoffs]\label{cutoff}
On $L^2((0,\infty);\C^2)$ consider
\[
 H=-2i\sigma_2\frac{d}{du}+4\pi e^u\sigma_1+p\sigma_3+K
\]
with any fixed selfadjoint boundary condition at $0$. If $p\in W^{1,\infty}(0,\infty)$ is real and $K$ is bounded and selfadjoint with finite rank, then the number of eigenvalues of $H$ in $(0,T]$, counted with multiplicity, satisfies
\[
 N_{H,+}(T)=W_0(T)+O(1),\qquad
 W_0(T)=\frac{T}{2\pi}\left(\log\frac{T}{2\pi}-1\right).
\]
Consequently the positive eigenvalues cannot be the positive ordinates of the nontrivial zeta zeros, counted with multiplicity. No assumption of RH is needed.
\end{cor}

\begin{proof}
First keep $\psi_2(0)=0$ and put $H_s=H_0+s p\sigma_3$ for $0\leq s\leq1$. The square $H_0^2=-4\,d^2/du^2+m^2-2m\sigma_3$ has the Robin condition $2\psi_1'(0)+m(0)\psi_1(0)=0$ and the Dirichlet condition $\psi_2(0)=0$. After $u=2x$, each component has count $W_0(T)+O(1)$ through $T^2$ by \eqref{Morse} with $C=4\pi$ and $\alpha=2$. Since $\sigma_3$ anticommutes with $H_0$ and preserves its domain, the positive count of $H_0$ is $W_0(T)+O(1)$.

To count positive eigenvalues when the perturbation breaks the symmetry, we seek arbitrarily high levels that no eigenvalue crosses. Since $p\sigma_3$ preserves $\operatorname{dom}H_0$, the squares have a common domain and
\[
 H_s^2-H_0^2=s^2p^2 I+2s p'\sigma_1,\qquad
 \|H_s^2-H_0^2\|\leq C_p\coloneqq\|p\|_\infty^2+2\|p'\|_\infty .
\]
For large $n$ let $T$ range over $n\leq W_0(T)\leq n+1$. The resulting interval of $T^2$ contains only $O(1)$ eigenvalues of $H_0^2$ and has length tending to infinity since $W_0'(T)/(2T)\to0$. Choose $t_n$ in this range with $\operatorname{dist}(t_n^2,\sigma(H_0^2))>C_p$. By min--max, $t_n\notin\sigma(H_s)$ for all $s$. Fix one such $t_{n_0}$. By norm resolvent continuity the count in $(t_{n_0},t_n)$ is constant in $s$ for $n>n_0$. Thus $N_{H_1,+}(t_n)=n+O(1)$ and the estimate extends by monotonicity to all large $T$.

Finally, count eigenvalues in $[0,T]$ by applying min--max to $\|(H-T/2)\psi\|_2^2$ at level $T^2/4$. The forms for $H$ and $H_1$ agree on the common restriction $\psi(0)=0$, $K\psi=0$, of codimension at most $1+\operatorname{rank}K$ in each form domain. Hence their counts differ by $O(1)$, also after omitting zero.

Without RH the Riemann--von Mangoldt formula counts all nontrivial zeros with $0<\im\rho\leq T$. Away from zero ordinates the count is $W_0(T)+S(T)+O(1)$. By Selberg's unconditional second moment estimate \cite[(1.4)]{CQ}, the mean square of $S$ tends to infinity. Hence the remainder is unbounded.
\end{proof}

The bound may depend on $X$ and leaves open the behavior of a limiting operator as $X\to\infty$, a question raised by Kr\"uger \cite[Section 7]{K2}.

\section*{How the construction arose}\pdfbookmark[1]{How the construction arose}{origins}
In the fall of 2025, my doctoral student Tilila Karani and I began discussing informally whether a one dimensional Dirac operator with $\PT$ symmetry could give a spectral interpretation of the Riemann zeta zeros. But what potential would produce the zeros?

Discussions with Romain Speciel during the special session on Spectral Geometry at the Canadian Mathematical Society's Winter Meeting in December 2026 prompted me to revisit this question. After the OpenAI preprint \cite{O} appeared, I asked OpenAI Codex (GPT~6.3~Astra) to look for a Dirac operator with analytic coefficients and possibly $\PT$ symmetry. I suggested testing candidates against the asymptotic zero count. Codex proposed making the square of the first component of an eigenfunction equal to the integrand in Riemann's Fourier formula \eqref{Fourier}. That choice determines the potential $q=-F'/(2F)$ in \eqref{Dirac}. Codex carried out the mathematical investigation, developed the proofs, searched the literature and drafted the manuscript.

The tensor argument in \cite{O} played no part in choosing the potential. A subsequent literature search identified Hedenmalm's earlier scalar problem \cite{H}. Section~\ref{count} gives the precise relation between the two equations.

The OpenAI preprint \emph{The extended Riemann hypothesis for Dedekind zeta functions} \cite{O} proved useful in two ways. Its Theorem~1.1 implies that the spectra of the operators in Theorems~\ref{main}, \ref{scalarthm} and~\ref{ded} and Corollary~\ref{dedscalar} are real. Together with the result of Rodgers and Tao \cite{RT}, it locates the transition in Theorem~\ref{transition} at $t=0$. Its explicit formula \cite[(3.8)]{O} prompted the comparison of prime weights in the resolvent trace in Section~\ref{count}. Importantly, the spectral identification and completeness proofs are independent of the extended Riemann hypothesis.

In preparing Version~2, I substantially revised the treatment of the Riemann zeta function. One question in particular changed the scope of the paper. Since the first equation of the Dirac system makes no reference to the second component, could we dispense with that component altogether? The answer is yes, provided we change the coefficient in the first equation and impose an integral condition. Section~\ref{scalar} gives the construction and Section~\ref{numberfields} extends it to Dedekind zeta functions.

Version~2 also interprets the critical line zeros as reflectionless frequencies, illustrates the Dirac and scalar eigenfunctions and shows how an arbitrarily small change in a single potential can produce Jordan blocks of every size greater than one. The number field examples show how arithmetic itself can force nontrivial Jordan blocks.

I have checked the proofs in my shorter manuscript, \emph{Riemann zeta zeros as 1-d Dirac eigenvalues}. I have not checked the additional arguments in the present paper, some of which also concern the Riemann zeta function. The material here on Dedekind zeta functions has not been checked by a human.

\paragraph{Acknowledgments.}
My research is supported by grants from the Simons Foundation (\#964018) and the National Science Foundation (\#2246537), as well as by a grant of access to OpenAI models through the ChatGPT for Academic Researchers program.

\bigskip
\noindent\begin{minipage}{\linewidth}
\small
\textbf{Richard S.\ Laugesen}\par
Department of Mathematics\par
University of Illinois Urbana--Champaign\par
Urbana IL 61801, USA\par
\href{mailto:Laugesen@illinois.edu}{\texttt{Laugesen@illinois.edu}}\qquad
\href{https://orcid.org/0000-0003-1106-7203}{ORCID 0000-0003-1106-7203}\par
\medskip
\footnotesize
\textbf{License.} To the extent of the rights held by the depositor, this manuscript and its \TeX{} source are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}.\par
\end{minipage}
\end{document}